%% file: main.tex
\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb}
\usepackage[a4paper,hmargin=2.5cm,vmargin=2.6cm]{geometry}
\usepackage{longtable,booktabs,array,calc}
\usepackage[hidelinks]{hyperref}
\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}

\allowdisplaybreaks
\title{The exact worst-case conditional entropy of one-shot channel simulation at fixed mutual information}
\author{Neenv Menon\\ \small University of California, Riverside}
\date{}
\begin{document}
\maketitle
\begin{abstract}
\input{abstract}
\end{abstract}
\input{body}
\end{document}

%% file: abstract.tex
For a random pair \((X,Y)\), let \(H^*(X\to Y)\) be the infimum of the
conditional entropy \(H(Y\mid R)\) over random elements \(R\)
independent of \(X\) with \(Y\) a function of \((X,R)\). In bits, it is
within one bit of the least expected description length in one-shot
channel simulation with unlimited common randomness. Li
(arXiv:2501.13736) defined its supremum over finite-valued pairs with
mutual information \(I(X;Y)=I\), for an equivalent definition without
the functional constraint, and Li (arXiv:2611.13397) determined it up to
a term vanishing as \(I\to\infty\). We show it equals
\(F(I)=\inf_{0<\beta<1}(I+\ln\Gamma(1-\beta)-\gamma\beta)/\beta\) nats
for every \(I\ge 0\), where \(\gamma\) is Euler's constant. As
\(I\to 0\), \(F(I)\sim(\pi/\sqrt{3})\sqrt{I}\). As \(I\to\infty\),
\(F(I)=I+\ln I+1-\gamma+(\ln I+1-\gamma)/I+O((\ln I)^2/I^2)\), where the
first three terms are Li's. The upper bound uses the Poisson functional
representation with a power-law index code, and the lower bound uses
Gumbel max-stability and exponentially tilted channels. The proofs were
found with AI systems and no human has checked them. For finite
alphabets the equality has been formalized in Lean 4 through simpler
variants of the proofs; no human has read the formal statement.

%% file: body.tex
\section{1. Introduction}\label{introduction}

\subsection{1.1 Setting}\label{setting}

Logarithms are natural and entropies are in nats. Throughout, \(\gamma\)
is Euler's constant, \(\Gamma\) the gamma function,
\(\psi=\Gamma'/\Gamma\) the digamma function and \(\zeta\) the Riemann
zeta function. For a joint law \(P_{XY}\) let

\[H^*(X\to Y)=\inf\big\{H(Y\mid R):\ R\ \text{independent of }X,\ Y=f(X,R),\ (X,Y)\sim P_{XY}\big\}.\qquad(1.1)\]

Here \(R\) may be any random element and \(f\) any jointly measurable
map (Section 2). This is \(H^*\) of Li {[}2, eq. (1){]},
\(H_{\mathrm c}^*\) of Li {[}1, eq. (25){]} (defined there without the
constraint \(Y=f(X,R)\); the two agree by {[}3, Proposition 3{]}),
\(I+\Psi\) of Li and El Gamal {[}3{]} and \(R^*\) of Flamich et
al.~{[}4{]}.

\subsection{1.2 The function, and what was known about
it}\label{the-function-and-what-was-known-about-it}

Li {[}1, Remark 22 of version 4{]} defines

\[H_{\mathrm c}^{**}(I)=\sup\big\{H_{\mathrm c}^*(X\to Y):\ X,Y\ \text{finite-valued},\ I(X;Y)=I\big\},\]

and asks for its behavior as \(I\to\infty\). Li {[}2{]} settles this,
with a constant different from the one conjectured in {[}1{]} after
Theorem 20: in bits,
\(H_{\mathrm c}^{**}(I)=I+\log I+(1-\gamma)\log e-\log\log e+O(I^{-1}(\log I)^2)\),
with an upper bound for every \(I\) {[}2, Theorem 8{]} and a lower bound
for \(I>2\log e\) {[}2, Theorem 10{]}.

Let \(K_{\mathrm e}(\beta)=-\beta-\ln(1-\beta)\) and
\(\kappa(t)=t-\ln(1+t)\), so that
\(\inf_{0<\beta<1}(c+K_{\mathrm e}(\beta))/\beta=\kappa^{-1}(c)\) (Lemma
3.5). In nats, the published bounds at every \(I\) are:

\begin{itemize}
\tightlist
\item
  \(H_{\mathrm c}^{**}(I)\ge\kappa^{-1}(I)\) for every \(I>0\) {[}1,
  Theorem 20 of version 4{]}. That theorem gives a continuous pair.
  Finite pairs with exactly this \(I\) follow from the quantization in
  its footnote and the padding step in the proof of {[}2, Theorem 10{]};
  combining the two is ours and is not written out here.
\item
  \(H^*\le\kappa^{-1}(I+1-\gamma)\) {[}2, eqs. (5) and (11){]}.
\item
  \(H^*\le\kappa^{-1}(I)+1\), from \(H^*\le I_{\mathrm F}+1\) for the
  functional information \(I_{\mathrm F}\) of {[}4, Definition 3{]}
  (Flamich et al.~{[}4{]}, Hill et al.~{[}5{]}) and {[}2, eq. (10){]}.
\end{itemize}

Rearranged, the published bounds read

\[\inf_{0<\beta<1}\frac{I+K_{\mathrm e}(\beta)}{\beta}\ \le\ H_{\mathrm c}^{**}(I)\ \le\ \inf_{0<\beta<1}\frac{I+1-\gamma+K_{\mathrm e}(\beta)}{\beta}.\]

\subsection{1.3 Main result}\label{main-result}

\textbf{Theorem 1.1.} Let \(L(\beta)=\ln\Gamma(1-\beta)-\gamma\beta\)
and \(F(I)=\inf_{0<\beta<1}\,(I+L(\beta))/\beta\). For every \(I\ge0\),

\[\sup\big\{H^*(X\to Y):\ X,Y\ \text{finite-valued},\ I(X;Y)=I\big\}=F(I).\]

For \(I=0\) both sides are \(0\). For \(I>0\) the infimum is attained
only at the \(\beta_0\in(0,1)\) with
\(\beta_0L'(\beta_0)-L(\beta_0)=I\),
\(F(I)=L'(\beta_0)=-\psi(1-\beta_0)-\gamma\), and no pair with
finite-valued \(Y\) attains the supremum. The bound
\(H^*(X\to Y)\le F(I(X;Y))\) holds for every pair on Polish spaces with
\(I(X;Y)<\infty\).

Here \(L\) is the cumulant generating function of \(G-\gamma\) for a
standard Gumbel variable \(G\), and
\(K_{\mathrm e}\le L\le K_{\mathrm e}+1-\gamma\) on \((0,1)\) (Lemma
3.5). So \(F\) is the published lower bound with \(L\) in place of
\(K_{\mathrm e}\). \(F\) is concave and nondecreasing with \(F(0)=0\)
(Proposition 3.2), and \(F(I)\) is the supremum of the mean of
\(G-\gamma\) over changes of law of relative entropy at most \(I\)
(Proposition 3.3). By Proposition 3.4,

\[F(I)\sim\frac{\pi}{\sqrt3}\sqrt I\quad(I\to0),\qquad F(I)=I+\ln I+1-\gamma+\frac{\ln I+1-\gamma}{I}+O\Big(\frac{(\ln I)^2}{I^2}\Big)\quad(I\to\infty).\]

\subsection{1.4 What is new and what is
not}\label{what-is-new-and-what-is-not}

As \(I\to0\) neither published upper bound of Section 1.2 tends to
\(0\), and the published lower bound is \(\sqrt{2I}\,(1+o(1))\). An
upper bound of order \(\sqrt I\ln(1/I)\) follows from a theorem of
Yehudayoff {[}15{]} (Remark 4.10; our inference, not stated in
{[}15{]}). The exact value is
\(F(I)\sim(\pi/\sqrt3)\sqrt I\approx1.81\sqrt I\).

As \(I\to\infty\), \(F\) has the three leading terms of Li's result
{[}2{]} and fixes the next one as \((\ln I+1-\gamma)/I\), where the
tighter published upper bound, \(\kappa^{-1}(I+1-\gamma)\), has
\((\ln I+2-\gamma)/I\). For \(I\ge100\) the gain over that bound is
below 0.01 nat.

What appears to be new (not found in the papers cited here or in the
citing papers we could obtain):

\begin{itemize}
\tightlist
\item
  the channel-independent code normalized over the realized process
  (Proposition 4.9). The log-moment of its normalizer (Lemma 4.8) can
  also be read off from {[}6, eq. (10){]}
\item
  the use of the dual inequality, in the quantized form of Lemma 5.2, as
  a converse for \(H^*\)
\item
  the closed form with matching bounds at every \(I\)
\end{itemize}

What is not new:

\begin{itemize}
\tightlist
\item
  the function {[}1, Remark 22{]} and its expansion to third order as
  \(I\to\infty\) {[}2{]}
\item
  the bounds of Section 1.2 and the vanishing upper bound that follows
  from {[}15{]} (Remark 4.10)
\item
  the variational duality behind Proposition 3.3 {[}18{]}
\item
  the dual inequality for Gumbel variables, in Galichon and Salanié
  {[}16, 20{]}
\item
  the ingredients credited in Section 1.5
\end{itemize}

The constant \(C_{32}\) of the Optimization Constants in Mathematics
repository {[}13{]} is a limsup as \(I\to\infty\) and is unchanged. He
{[}17{]} treats the discrete-layered-entropy constant of {[}1, Section
VI-C, eq. (36){]}, which is not \(H_{\mathrm c}^{**}(I)\).

\subsection{1.5 Proof ingredients and
credit}\label{proof-ingredients-and-credit}

\emph{Upper bound.} The Poisson functional representation is due to Li
and El Gamal {[}3, Definition 1 and Appendix A{]}. Lemmas 4.2 to 4.5
follow Flamich et al.~{[}4, Theorem 5, eqs. (37) to (40){]}, who use a
channel-dependent weight and bound its normalizer by Jensen's
inequality. Here the weight is \(T_k^{-1/\beta}\) for every channel.
Jensen's inequality is not available, since the normalizer \(S\) has
\(\mathbb E S=\infty\), and \(\mathbb E\ln S\) is computed exactly
(Lemma 4.8). Power-law codes go back to the Zipf code of {[}3{]}. Li's
proof of {[}2, Theorem 3{]} uses the cross-entropy against a capped
power-law density, and in the case {[}2, eq. (11){]} the variable
\(W=\bar fV\) of that proof has the law of the selected arrival time
\(T_K\), by Lemmas 4.3 and 4.4 (our computation, not stated in {[}2{]}).
Both facts used in Lemma 4.8 are in Liu et al.~{[}6{]}: the selector
\(\Pr(K=k)\propto\tilde T_k^{-\alpha}\) of their Section 4, and the
exponential race and the Poisson process of rate
\(\Gamma(1-\alpha^{-1})\) of their Appendices D to F. Their eq. (10) is
the Laplace transform of the sum itself, so \(S\) is a positive stable
variable and \(\mathbb E\ln S\) can also be read off from it.

\emph{Lower bound.} Theorem 20 of {[}1{]} can be read as an
exponentially tilted channel with the functional information as
converse, which cannot exceed \(\kappa^{-1}(I)\) {[}2, eq. (10){]}.
Lemma 5.2 replaces that converse. Its inequality, for unquantized
independent Gumbel variables and an arbitrary selector, with its
equality case, is in Galichon and Salanié {[}16, Section 2.2: Definition
1, Theorem 1 and eq. (2.5); Section 2.4: Example 2.1{]}, and already in
their 2012 working paper {[}20, Proposition 2 and Example 1{]}. Chiong,
Galichon and Shum {[}21, Example 1 and Proposition 2{]} restate it with
Euler's constant explicit, and the equality case for the maximum goes
back at least to Hotz and Miller {[}22, eq. (4.12){]}. {[}20{]} is the
earliest statement for an arbitrary selector that we documented, and we
did not read the earlier discrete-choice literature in full. Lemma 5.2
rests on Gumbel max-stability and an entropy identity of Hazan et
al.~{[}7, Theorem 1 and Corollary 2{]}, and the inequality for an
arbitrary selector is two lines from their Theorem 1.

\emph{Other.} The reduction to mixtures of deterministic maps (Lemma
2.3) is standard: {[}3{]}, {[}4, Appendix B, proof of Proposition 6{]}
for finite alphabets, and Coban, Shkel and Telatar {[}8, Lemma 1{]}. The
exact value of \(H^*\) for two-input channels {[}8, Lemma 3{]} is used
in Section 7.

\subsection{1.6 Organization and status}\label{organization-and-status}

Sections 2 to 6 prove the theorem. Sections 7 and 8 give numerical
values and applications. Appendices A and B give shorter proofs of both
bounds for finite alphabets, and the Lean proofs of Section 9 follow
them. The proofs in this paper were found and written by AI systems, and
no human has checked them (Section 9).

\section{2. Definitions and
conventions}\label{definitions-and-conventions}

\subsection{2.1 Conventions}\label{conventions}

All spaces are Polish with their Borel \(\sigma\)-fields unless said
otherwise, and maps between them are Borel measurable.
\(\mathrm{Exp}(\lambda)\) is the law on \((0,\infty)\) with density
\(\lambda e^{-\lambda t}\); we also write \(\mathrm{Exp}(\lambda)\) for
a variable with that law. We use the following standard facts.

(F1) \(\int_0^\infty\ln t\,e^{-t}\,dt=\Gamma'(1)=-\gamma\) and
\(\int_0^\infty|\ln t|\,e^{-t}\,dt<\infty\). Hence, if
\(W\sim\mathrm{Exp}(\lambda)\), then \(\lambda W\sim\mathrm{Exp}(1)\),
\(\ln W\) is integrable and \(\mathbb E\ln W=-\gamma-\ln\lambda\).

(F2) A standard Gumbel variable \(G\) has distribution function
\(\exp(-e^{-g})\); equivalently \(G=-\ln T\) with
\(T\sim\mathrm{Exp}(1)\). So \(\mathbb E|G|<\infty\),
\(\mathbb EG=\gamma\), and
\(\mathbb Ee^{\beta G}=\mathbb ET^{-\beta}=\Gamma(1-\beta)\) for
\(\beta<1\), while \(\mathbb Ee^{\beta G}=\infty\) for \(\beta\ge1\).

(F3) \(t\ln(1/t)\le1/e\) for \(0<t\le1\). Hence, for probability
measures \(Q\ll P\) with density \(\rho=dQ/dP\), the negative part of
\(\ln\rho\) is \(Q\)-integrable:
\(\int(\ln\rho)^-\,dQ=\int\rho\,(\ln\rho)^-\,dP\le1/e\). The relative
entropy \(D(Q\,\|\,P)=\int\ln\rho\,dQ\in[0,\infty]\) is therefore well
defined; \(D(Q\,\|\,P)=\infty\) if \(Q\) is not absolutely continuous
with respect to \(P\). The mutual information is
\(I(X;Y)=D(P_{XY}\,\|\,P_X\otimes P_Y)\).

(F4) For a probability measure \(\mu\) on a Polish space, the entropy is
\(H(\mu)=\sum_{y:\mu\{y\}>0}\mu\{y\}\ln(1/\mu\{y\})\) if \(\mu\) is
concentrated on a countable set, and \(H(\mu)=\infty\) otherwise. For a
random element \(Z\), \(H(Z)\) is the entropy of its law. In both cases
\(H(\mu)=\int\ln(1/\mu\{y\})\,\mu(dy)\) with \(\ln(1/0)=\infty\). If
\(g\) is a map, then \(H(g(Z))\le H(Z)\), because
\(\Pr(g(Z)=g(z))\ge\Pr(Z=z)\) for every \(z\). For probability vectors
\(p,q\) on a countable set, Gibbs' inequality
\(H(p)\le\sum_kp_k\ln(1/q_k)\) holds with values in \([0,\infty]\): the
terms \(p_k\ln(p_k/q_k)\) have summable negative parts by (F3), so
\(\sum_kp_k\ln(1/q_k)=H(p)+D(p\,\|\,q)\) with \(D(p\,\|\,q)\ge0\).

\subsection{2.2 Functional representations and the definition of the
quantity
studied}\label{functional-representations-and-the-definition-of-the-quantity-studied}

\textbf{Definition 2.1.} Let \((X,Y)\) have law \(P_{XY}\) on
\(\mathcal X\times\mathcal Y\). A \emph{functional representation} of
\((X,Y)\) is a pair \((R,f)\), where \(R\) is a random element of a
measurable space \((\mathcal W,\mathcal A)\), defined on a probability
space that also carries a variable \(X\sim P_X\) and independent of
\(X\), and \(f:\mathcal X\times\mathcal W\to\mathcal Y\) is measurable
for the product \(\sigma\)-field, such that \((X,f(X,R))\sim P_{XY}\).
For \(w\in\mathcal W\) write \(\varphi_w=f(\cdot,w)\), a measurable map
from \(\mathcal X\) to \(\mathcal Y\). With \(Y=f(X,R)\) we set

\[H(Y\mid R)=\mathbb E\,H\big(\varphi_R(X)\big)=\int H\big(\varphi_w(X)\big)\,P_R(dw),\qquad(2.1)\]

where \(H(\varphi_w(X))\) is the entropy of the law of \(\varphi_w(X)\)
under \(X\sim P_X\), and

\[H^*(X\to Y)=\inf\big\{H(Y\mid R):\ (R,f)\ \text{a functional representation of }(X,Y)\big\}.\]

No restriction is placed on the space \(\mathcal W\). Given \(R=w\) the
output is \(\varphi_w(X)\), and \(X\) is independent of \(R\), so the
law of \(\varphi_w(X)\) is a regular conditional law of \(Y\) given
\(R=w\). Thus (2.1) is the usual conditional entropy when \(R\) is
discrete, and the expected entropy of the conditional law in general.
Equation (2.1) is used as the definition of \(H(Y\mid R)\).

\textbf{Lemma 2.2 (measurability).} In Definition 2.1 the map
\(w\mapsto H(\varphi_w(X))\) is \(\mathcal A\)-measurable with values in
\([0,\infty]\). So (2.1) is well defined.

\emph{Proof.} Let \(\mu_w\) be the law of \(\varphi_w(X)\). For every
Borel set \(B\subset\mathcal Y\),
\(\mu_w(B)=\int\mathbf 1\{f(x,w)\in B\}\,P_X(dx)\) is measurable in
\(w\) by Tonelli's theorem. Let \(B_1,B_2,\dots\) be a countable base of
the topology of \(\mathcal Y\) and let \(\mathcal P_n\) be the finite
partition of \(\mathcal Y\) generated by \(B_1,\dots,B_n\). Write
\(c_n(y)\) for the cell of \(\mathcal P_n\) that contains \(y\). The
cells decrease with \(n\), and \(\bigcap_nc_n(y)=\{y\}\) because two
distinct points are separated by some \(B_i\). For a probability measure
\(\mu\) on \(\mathcal Y\) put

\[h_n(\mu)=\sum_{C\in\mathcal P_n}\mu(C)\ln\frac1{\mu(C)}=\int\ln\frac1{\mu(c_n(y))}\,\mu(dy).\]

The integrand is nonnegative and nondecreasing in \(n\), and it
converges to \(\ln(1/\mu\{y\})\) because \(\mu(c_n(y))\) decreases to
\(\mu\{y\}\). By monotone convergence and (F4), \(h_n(\mu)\) increases
to \(H(\mu)\). Each \(w\mapsto h_n(\mu_w)\) is measurable, being a
finite sum of measurable functions, so
\(w\mapsto H(\mu_w)=\sup_nh_n(\mu_w)\) is measurable. \(\square\)

\textbf{Lemma 2.3 (finite pairs).} Let \(\mathcal X\) and \(\mathcal Y\)
be finite with \(P_X(x)>0\) for every \(x\), and let \(\Phi\) be the
finite set of all maps \(\varphi:\mathcal X\to\mathcal Y\). Then

\begin{multline*}H^*(X\to Y)=\min\Big\{\sum_{\varphi\in\Phi}\alpha(\varphi)\,H(\varphi(X)):\ \alpha\ \text{a probability vector on }\Phi,\\ \sum_{\varphi}\alpha(\varphi)\mathbf 1\{\varphi(x)=y\}=P_{Y\mid X}(y\mid x)\ \text{for all }x,y\Big\}.\end{multline*}

In particular the infimum in the definition of \(H^*\) is attained by a
representation whose \(R\) takes finitely many values.

\emph{Proof.} Let \((R,f)\) be a functional representation. For each
\(\varphi\in\Phi\) the set
\(\{w:\varphi_w=\varphi\}=\bigcap_x\{w:f(x,w)=\varphi(x)\}\) is
measurable, as a finite intersection of sections of measurable sets. Let
\(\alpha(\varphi)=\Pr(\varphi_R=\varphi)\). Then (2.1) reads
\(H(Y\mid R)=\sum_\varphi\alpha(\varphi)H(\varphi(X))\), and
\(\Pr(X=x,f(X,R)=y)=P_X(x)\sum_\varphi\alpha(\varphi)\mathbf 1\{\varphi(x)=y\}\)
by independence, so \(\alpha\) satisfies the constraint. Conversely, if
\(\alpha\) satisfies the constraint, let \(R\) be a random element of
\(\Phi\) with law \(\alpha\), independent of \(X\), and
\(f(x,\varphi)=\varphi(x)\). The set of admissible \(\alpha\) is
compact, it is nonempty (it contains
\(\alpha(\varphi)=\prod_xP_{Y\mid X}(\varphi(x)\mid x)\)), and the
objective is linear, so the minimum exists. \(\square\)

Lemma 2.3 is not used in the proof of Theorem 1.1 given in Sections 3 to
6 (the first part of its proof is used in Appendix B). It is the linear
program used in the numerical checks of Section 7, and it shows that for
finite pairs nothing changes if \(R\) is required to be finite-valued.

\textbf{Remark 2.4 (the definition without the functional constraint).}
Li {[}1, eq. (25){]} defines \(H_{\mathrm c}^*(X\to Y)\) as the infimum
of \(H(Y\mid S)\) over variables \(S\) that are independent of \(X\) and
jointly distributed with \((X,Y)\), without requiring \(Y\) to be a
function of \((X,S)\). The two definitions agree by Li and El Gamal
{[}3, Proposition 3{]}. That proposition (its part 1) is quoted here and
not proved, and the equivalence is not part of the formal statement of
Section 9. The displayed equality of Theorem 1.1, which concerns
finite-valued pairs, does not depend on this equivalence, nor on whether
\(S\) may be an arbitrary random element or only a finite-valued
variable. For a finite-valued pair, Lemma 2.3 gives a functional
representation whose \(R\) is finite-valued and attains \(H^*\) (apply
the lemma after removing the values of \(X\) of probability \(0\); on
these values \(f\) may be defined arbitrarily, since they affect neither
the law of \((X,f(X,R))\) nor any \(H(\varphi_w(X))\)); this \(R\) is
admissible as \(S\), so \(H_{\mathrm c}^*\le H^*\), and the upper bound
of Section 4 holds for \(H_{\mathrm c}^*\). The lower bound of Section 5
is proved in Remark 5.4 for every \(S\) independent of \(X\). Hence the
supremum over finite-valued pairs with \(I(X;Y)=I\) equals \(F(I)\) for
either definition.

\section{3. Main theorem and properties of the
function}\label{main-theorem-and-properties-of-the-function}

Theorem 1.1 is proved in parts: the statements about the infimum that
defines \(F\) in Proposition 3.2; the upper bound in Proposition 4.9;
the lower bound in Proposition 5.9; the equality and the case \(I=0\) in
Section 6; and the fact that the supremum is not attained in Proposition
6.1. This section collects the properties of \(L\) and \(F\).

\textbf{Lemma 3.1 (the function \(L\)).} For \(0\le\beta<1\),

\[L(\beta)=\sum_{k\ge2}\frac{\zeta(k)}{k}\beta^k,\qquad L'(\beta)=-\psi(1-\beta)-\gamma=\sum_{k\ge2}\zeta(k)\beta^{k-1},\qquad(3.1)\]

so \(L(0)=L'(0)=0\), and \(L\), \(L'\) and \(L''\) are positive on
\((0,1)\). The function

\[\iota(\beta)=\beta L'(\beta)-L(\beta)=\sum_{k\ge2}\Big(1-\frac1k\Big)\zeta(k)\beta^k\qquad(3.2)\]

is continuous and strictly increasing on \([0,1)\), with \(\iota(0)=0\)
and \(\iota(\beta)\to\infty\) as \(\beta\to1\), and
\(\iota'(\beta)=\beta L''(\beta)=\beta\psi'(1-\beta)\). Moreover
\(L(\beta)=\ln\mathbb Ee^{\beta(G-\gamma)}\) for \(\beta<1\), where
\(G\) is a standard Gumbel variable, and
\(\mathbb Ee^{\beta(G-\gamma)}=\infty\) for \(\beta\ge1\).

\emph{Proof.} The series
\(\psi(1+z)=-\gamma+\sum_{k\ge2}(-1)^k\zeta(k)z^{k-1}\) holds for
\(|z|<1\) {[}14, eq. 5.7.4{]}. With \(z=-\beta\) it gives the second
formula in (3.1), since \(L'(\beta)=-\psi(1-\beta)-\gamma\) by
differentiation. Integrating from \(0\), where \(L(0)=\ln\Gamma(1)=0\),
gives the first. All coefficients are positive, which gives the signs,
and (3.2) follows by subtracting the two series. The series (3.2) has
positive coefficients, so \(\iota\) is continuous and strictly
increasing with \(\iota(0)=0\); and since \(\zeta(k)\ge1\) and
\(1-1/k\ge1/2\),
\(\iota(\beta)\ge\frac12\sum_{k\ge2}\beta^k=\beta^2/(2(1-\beta))\to\infty\).
Differentiating \(\iota=\beta L'-L\) gives \(\iota'=\beta L''\), and
\(L''(\beta)=\psi'(1-\beta)\). The last statement is (F2). \(\square\)

\textbf{Proposition 3.2 (the infimum).} (a) For \(I>0\) let
\(\beta_0\in(0,1)\) be the unique solution of \(\iota(\beta_0)=I\). The
function \(\beta\mapsto(I+L(\beta))/\beta\) is strictly decreasing on
\((0,\beta_0]\) and strictly increasing on \([\beta_0,1)\). So the
infimum that defines \(F(I)\) is attained only at \(\beta_0\), and

\[F(I)=\frac{I+L(\beta_0)}{\beta_0}=L'(\beta_0)=-\psi(1-\beta_0)-\gamma.\]

(b) \(F(0)=0\), and the infimum is not attained for \(I=0\).

(c) \(F\) is concave and nondecreasing on \([0,\infty)\).

\emph{Proof.} (a) By Lemma 3.1 the solution \(\beta_0\) exists and is
unique. We have

\[\frac{d}{d\beta}\,\frac{I+L(\beta)}{\beta}=\frac{\beta L'(\beta)-L(\beta)-I}{\beta^2}=\frac{\iota(\beta)-I}{\beta^2},\]

which is negative for \(\beta<\beta_0\) and positive for
\(\beta>\beta_0\). At \(\beta_0\), \(I+L(\beta_0)=\beta_0L'(\beta_0)\).
(b) For \(I=0\) the function is \(L(\beta)/\beta\), which is positive on
\((0,1)\) and tends to \(L'(0)=0\) as \(\beta\to0\). (c) For each
\(\beta\) the function \(I\mapsto(I+L(\beta))/\beta\) is affine and
increasing, and an infimum of such functions is concave and
nondecreasing. \(\square\)

\textbf{Proposition 3.3 (dual form).} Let \(\mathrm{Gum}\) be the
standard Gumbel law on \(\mathbb R\) and \(Z(g)=g-\gamma\). For every
probability measure \(Q\) on \(\mathbb R\) with
\(D(Q\,\|\,\mathrm{Gum})<\infty\) the mean
\(\mathbb E_QZ\in[-\infty,\infty)\) is well defined, and for every
\(I\ge0\)

\[\sup\big\{\mathbb E_QZ:\ D(Q\,\|\,\mathrm{Gum})\le I\big\}=F(I).\]

For \(I>0\) the supremum is attained at the law
\(\mathrm{Gum}_{\beta_0}\) with density
\(d\mathrm{Gum}_{\beta_0}/d\mathrm{Gum}=e^{\beta_0Z-L(\beta_0)}\).

\emph{Proof.} For \(0\le\beta<1\) let \(\mathrm{Gum}_\beta\) have
density \(e^{\beta Z-L(\beta)}\) with respect to \(\mathrm{Gum}\); this
is a probability measure by Lemma 3.1. Let
\(D(Q\,\|\,\mathrm{Gum})<\infty\) and \(0<\beta<1\). Then
\(Q\ll\mathrm{Gum}\), and \(\mathrm{Gum}\) and \(\mathrm{Gum}_\beta\)
are mutually absolutely continuous, so \(Q\)-almost surely

\[\ln\frac{dQ}{d\mathrm{Gum}}=\ln\frac{dQ}{d\mathrm{Gum}_\beta}+\beta Z-L(\beta).\qquad(3.3)\]

By (F3) the negative parts of \(\ln(dQ/d\mathrm{Gum})\) and of
\(\ln(dQ/d\mathrm{Gum}_\beta)\) are \(Q\)-integrable, and the positive
part of \(\ln(dQ/d\mathrm{Gum})\) is \(Q\)-integrable because
\(D(Q\,\|\,\mathrm{Gum})<\infty\). By (3.3),
\(\beta Z^+\le(\ln(dQ/d\mathrm{Gum}))^++(\ln(dQ/d\mathrm{Gum}_\beta))^-+L(\beta)\),
so \(Z^+\) is \(Q\)-integrable and \(\mathbb E_QZ\in[-\infty,\infty)\)
is well defined. If \(\mathbb E_QZ=-\infty\) there is nothing to prove.
Otherwise integrating (3.3) against \(Q\) gives
\(D(Q\,\|\,\mathrm{Gum})=D(Q\,\|\,\mathrm{Gum}_\beta)+\beta\,\mathbb E_QZ-L(\beta)\ge\beta\,\mathbb E_QZ-L(\beta)\).
Hence \(\mathbb E_QZ\le(D(Q\,\|\,\mathrm{Gum})+L(\beta))/\beta\) for
every \(\beta\in(0,1)\), and so \(\mathbb E_QZ\le F(I)\) whenever
\(D(Q\,\|\,\mathrm{Gum})\le I\).

For the equality let \(I>0\) and \(Q=\mathrm{Gum}_{\beta_0}\). If
\(G\sim\mathrm{Gum}_\beta\) then \(T=e^{-G}\) has density proportional
to \(t^{-\beta}e^{-t}\) on \((0,\infty)\), the gamma law with shape
\(1-\beta\), for which
\(\mathbb E\ln T=\Gamma'(1-\beta)/\Gamma(1-\beta)=\psi(1-\beta)\). So
\(\mathbb E_{\mathrm{Gum}_\beta}Z=-\psi(1-\beta)-\gamma=L'(\beta)\) and
\(D(\mathrm{Gum}_\beta\,\|\,\mathrm{Gum})=\mathbb E_{\mathrm{Gum}_\beta}[\beta Z-L(\beta)]=\beta L'(\beta)-L(\beta)=\iota(\beta)\).
At \(\beta=\beta_0\) this gives
\(D(\mathrm{Gum}_{\beta_0}\,\|\,\mathrm{Gum})=I\) and
\(\mathbb E_{\mathrm{Gum}_{\beta_0}}Z=L'(\beta_0)=F(I)\) by Proposition
3.2. For \(I=0\) the only admissible law is \(Q=\mathrm{Gum}\), with
\(\mathbb E_{\mathrm{Gum}}Z=0=F(0)\). \(\square\)

Proposition 3.3 is an interpretation of \(F\), and its proof is the
standard one: the inequality is the variational formula of Donsker and
Varadhan for relative entropy ({[}18{]}; see {[}19, Theorem 4.6{]})
applied to the functions \(\beta Z\), \(0<\beta<1\), and equality is
attained at an exponentially tilted law. It is not used in the proof of
Theorem 1.1, although the tilted laws \(\mathrm{Gum}_\beta\) are the
model for the channels of Section 5.

\textbf{Proposition 3.4 (expansions).} (a)
\(F(I)\sim(\pi/\sqrt3)\sqrt I\) as \(I\to0\).

(b) As \(I\to\infty\),

\[F(I)=I+\ln I+1-\gamma+\frac{\ln I+1-\gamma}{I}+O\Big(\frac{(\ln I)^2}{I^2}\Big).\]

\emph{Proof.} (a) By (3.1), \(L(\beta)\ge\zeta(2)\beta^2/2\) on
\((0,1)\), and \(L(\beta)\le\zeta(2)\beta^2/2+C\beta^3\) on \((0,1/2]\)
with \(C=\sum_{k\ge3}\zeta(k)2^{3-k}/k<\infty\). The first inequality
gives, by the inequality between the arithmetic and geometric means,

\[F(I)\ \ge\ \inf_{\beta>0}\Big(\frac I\beta+\frac{\zeta(2)\beta}2\Big)=\sqrt{2\zeta(2)I}.\]

For \(I\le\zeta(2)/8\) the choice \(\beta=\sqrt{2I/\zeta(2)}\le1/2\) in
the definition of \(F\) and the second inequality give
\(F(I)\le\sqrt{2\zeta(2)I}+C\beta^2=\sqrt{2\zeta(2)I}+2CI/\zeta(2)\).
Since \(\zeta(2)=\pi^2/6\), \(\sqrt{2\zeta(2)}=\pi/\sqrt3\), and the two
bounds give (a).

(b) Let \(I>0\), \(\beta_0\) as in Proposition 3.2, \(x=1-\beta_0\) and
\(u=1/x\). As \(I\to\infty\) we have \(\beta_0\to1\) by Lemma 3.1, so
\(u\to\infty\). From \(\Gamma(x)=\Gamma(1+x)/x\) and
\(\psi(x)=\psi(1+x)-1/x\), together with
\(\psi(1+x)=-\gamma+\zeta(2)x+O(x^2)\) and
\(\ln\Gamma(1+x)=-\gamma x+\zeta(2)x^2/2+O(x^3)\) as \(x\to0\) (the
series of {[}14, eq. 5.7.4{]} and its integral),

\[L'(\beta_0)=-\psi(x)-\gamma=u-\frac{\zeta(2)}u+O(u^{-2}),\qquad L(\beta_0)=\ln\Gamma(x)-\gamma(1-x)=\ln u-\gamma+O(u^{-2}).\]

Therefore, using \(\beta_0=1-1/u\),

\begin{gather*}I=\beta_0L'(\beta_0)-L(\beta_0)=u-\ln u-1+\gamma-\frac{\zeta(2)}u+O(u^{-2}),\\ F(I)-I=\frac{L'(\beta_0)}u+L(\beta_0)=\ln u+1-\gamma+O(u^{-2}).\end{gather*}

In particular \(I=u-\ln u-1+\gamma+O(1/u)\) and
\(F(I)=I+\ln u+1-\gamma+O(1/u^2)\). It remains to express \(\ln u\)
through \(I\). Write \(c=1-\gamma\). The first relation gives
\(u/I\to1\) and \(u=I+\ln u+c+O(1/I)\). Hence
\(\ln u=\ln I+\ln(u/I)=\ln I+O(\ln I/I)\), and then

\[\frac uI=1+\frac{\ln I+c}{I}+O\Big(\frac{\ln I}{I^2}\Big),\qquad\ln u=\ln I+\frac{\ln I+c}{I}+O\Big(\frac{(\ln I)^2}{I^2}\Big),\]

by \(\ln(1+\varepsilon)=\varepsilon+O(\varepsilon^2)\). Inserting this
in \(F(I)=I+\ln u+c+O(1/u^2)\) gives (b). \(\square\)

\textbf{Lemma 3.5 (comparison with the published window).} Let
\(K_{\mathrm e}(\beta)=-\beta-\ln(1-\beta)\) and
\(\kappa(t)=t-\ln(1+t)\). Then \(\kappa\) is an increasing bijection of
\([0,\infty)\), for every \(c\ge0\)

\[\inf_{0<\beta<1}\frac{c+K_{\mathrm e}(\beta)}{\beta}=\kappa^{-1}(c),\]

and \(K_{\mathrm e}\le L\le K_{\mathrm e}+1-\gamma\) on \((0,1)\).
Consequently \(\kappa^{-1}(I)\le F(I)\le\kappa^{-1}(I+1-\gamma)\) for
every \(I\ge0\).

\emph{Proof.} \(\kappa'(t)=t/(1+t)>0\) for \(t>0\), \(\kappa(0)=0\) and
\(\kappa(t)\to\infty\). Next, \(K_{\mathrm e}(0)=0\),
\(K_{\mathrm e}'(\beta)=\beta/(1-\beta)\), and
\(\beta K_{\mathrm e}'(\beta)-K_{\mathrm e}(\beta)=\beta/(1-\beta)+\ln(1-\beta)=\kappa(\beta/(1-\beta))\),
which increases from \(0\) to \(\infty\) on \((0,1)\). For \(c>0\) the
argument of Proposition 3.2(a), with \(K_{\mathrm e}\) in place of
\(L\), shows that the infimum is attained at the \(\beta_c\) with
\(\kappa(\beta_c/(1-\beta_c))=c\) and equals
\(K_{\mathrm e}'(\beta_c)=\beta_c/(1-\beta_c)=\kappa^{-1}(c)\). For
\(c=0\) the infimum is \(\lim_{\beta\to0}K_{\mathrm e}(\beta)/\beta=0\).
Finally
\(L(\beta)-K_{\mathrm e}(\beta)=\ln\Gamma(2-\beta)+(1-\gamma)\beta\)
vanishes at \(\beta=0\), equals \(1-\gamma\) at \(\beta=1\), and has
derivative \(1-\gamma-\psi(2-\beta)\), which lies in \((0,1)\) for
\(0<\beta<1\) because \(\psi\) is increasing with \(\psi(1)=-\gamma\)
and \(\psi(2)=1-\gamma\). So \(0\le L-K_{\mathrm e}\le1-\gamma\) on
\((0,1)\), and the last statement follows from the definitions.
\(\square\)

\section{4. Upper bound}\label{upper-bound}

In this section \((X,Y)\) is a pair on Polish spaces \(\mathcal X\),
\(\mathcal Y\) with \(I:=I(X;Y)<\infty\), and \(\beta\in(0,1)\) is
fixed. We prove \(H^*(X\to Y)\le(I+L(\beta))/\beta\).

\subsection{4.1 Poisson processes}\label{poisson-processes}

Let \(\mu\) be a \(\sigma\)-finite measure on a measurable space \(E\).
A \emph{Poisson process with intensity} \(\mu\) is a random measure
\(\Pi=\sum_{k}\delta_{\xi_k}\), the sum over a countable family of
random points of \(E\) (repetitions allowed), such that for pairwise
disjoint measurable sets \(B_1,\dots,B_m\) the counts
\(\Pi(B_1),\dots,\Pi(B_m)\) are independent and \(\Pi(B_i)\) has the
Poisson law with mean \(\mu(B_i)\) whenever \(\mu(B_i)<\infty\). (If
\(\mu(B)=\infty\), then \(\Pi(B)=\infty\) almost surely: \(B\) is a
disjoint union of sets \(B_1,B_2,\dots\) of finite measure, the sums
\(\Pi(B_1)+\dots+\Pi(B_j)\) are Poisson variables whose means tend to
\(\infty\) with \(j\), and so they exceed every fixed number with
probability tending to \(1\). This case is not used below.) Two
properties are immediate from this definition, because preimages of
disjoint sets are disjoint.

(P1) Restriction: for a measurable set \(C\), the points \(\xi_k\) that
lie in \(C\) form a Poisson process with intensity \(\mu(\cdot\cap C)\).

(P2) Mapping: if \(g:E\to E'\) is measurable and the image measure
\(\mu\circ g^{-1}\) is \(\sigma\)-finite, then
\(\sum_k\delta_{g(\xi_k)}\) is a Poisson process on \(E'\) with
intensity \(\mu\circ g^{-1}\).

These are the restriction theorem and the mapping theorem for Poisson
processes (Last and Penrose {[}11, Theorems 5.2 and 5.1{]}; see also
Kingman {[}10{]}, chapter ``Poisson processes in general spaces''). They
are proved here from the definition, so nothing below depends on how the
books formulate them. In both places where (P2) is applied below (Lemmas
4.2 and 4.8) the image measure has no atoms; a reader who uses a
formulation of the mapping theorem with that hypothesis can therefore
use it as well. We quote two standard theorems.

(P3) If \(E_1,E_2,\dots\) are independent \(\mathrm{Exp}(1)\) variables
and \(T_k=E_1+\dots+E_k\), then \(\sum_k\delta_{T_k}\) is a Poisson
process on \((0,\infty)\) with Lebesgue intensity ({[}11, Theorem
7.2{]}, the interval theorem; see also {[}10{]}, chapter ``Poisson
processes on the line'').

(P4) Marking theorem ({[}11, Theorem 5.6{]}; see also {[}10{]}, chapter
``Marked Poisson processes''): if \(\sum_k\delta_{\xi_k}\) is a Poisson
process on \(E\) with intensity \(\mu\) and \(\eta_1,\eta_2,\dots\) are
independent with a common law \(\nu\) on a Polish space \(E'\) and
independent of \((\xi_k)\), then \(\sum_k\delta_{(\xi_k,\eta_k)}\) is a
Poisson process on \(E\times E'\) with intensity \(\mu\otimes\nu\).

\subsection{4.2 The Poisson functional
representation}\label{the-poisson-functional-representation}

\textbf{Lemma 4.1 (a version of the density).} Since \(I<\infty\) we
have \(P_{XY}\ll P_X\otimes P_Y\). There is a measurable function
\(r:\mathcal X\times\mathcal Y\to[0,\infty)\), written \(r_x(y)\), that
is a version of \(dP_{XY}/d(P_X\otimes P_Y)\) and such that for every
\(x\in\mathcal X\)

\[P_x(B)=\int_Br_x(y)\,P_Y(dy)\]

is a probability measure on \(\mathcal Y\). The kernel \((P_x)\) is a
version of the conditional law of \(Y\) given \(X=x\). Moreover

\[\int(\ln r_x(y))^-\,P_{XY}(dx,dy)\le\frac1e,\qquad\int\ln r_x(y)\,P_{XY}(dx,dy)=I.\qquad(4.1)\]

\emph{Proof.} Let \(r\) be any measurable version of the density. For
measurable \(A\subset\mathcal X\),
\(\int_A\int r_x(y)P_Y(dy)P_X(dx)=P_{XY}(A\times\mathcal Y)=P_X(A)\), so
\(\int r_x\,dP_Y=1\) for \(P_X\)-almost every \(x\). The exceptional set
\(N\) is measurable and \(P_X\)-null; redefine \(r_x=1\) for \(x\in N\).
This is still a version of the density, and now every \(P_x\) is a
probability measure. For measurable \(A\) and \(B\),
\(\int_AP_x(B)P_X(dx)=P_{XY}(A\times B)\), so \((P_x)\) is a version of
the conditional law. The first part of (4.1) is (F3) and the second is
the definition of \(I\). \(\square\)

\textbf{The construction.} Let \(E_1,E_2,\dots\) be independent
\(\mathrm{Exp}(1)\) variables with values in \((0,\infty)\),
\(T_k=E_1+\dots+E_k\), and let the \emph{marks} \(Y_1,Y_2,\dots\) be
independent with law \(P_Y\) and independent of \((E_k)\). Let
\(R=((T_k)_{k\ge1},(Y_k)_{k\ge1})\), a random element of
\(\mathcal W=\mathcal T\times\mathcal Y^{\mathbb N}\), where
\(\mathcal T\) is the set of strictly increasing sequences in
\((0,\infty)\); \(R\) is taken independent of \(X\). A generic element
of \(\mathcal W\) is \(w=((t_k),(y_k))\). For \(x\in\mathcal X\) and
\(k\ge1\) put

\[a_k(x,w)=\frac{t_k}{r_x(y_k)}\ \text{ if }r_x(y_k)>0,\qquad a_k(x,w)=\infty\ \text{ otherwise}.\]

Let \(K(x,w)\) be the index \(k\) such that \(a_k(x,w)<a_j(x,w)\) for
every \(j\ne k\), if there is one (there is at most one), and
\(K(x,w)=1\) otherwise. Finally

\[f(x,w)=y_{K(x,w)}.\qquad(4.2)\]

By (P3) and (P4), \(\Pi=\sum_k\delta_{(T_k,Y_k)}\) is a Poisson process
on \((0,\infty)\times\mathcal Y\) with intensity
\(\mathrm{Leb}\otimes P_Y\).

\textbf{Lemma 4.2 (the image process).} For every \(x\in\mathcal X\) the
random measure

\[\Pi_x=\sum_{k:\,a_k(x,R)<\infty}\delta_{(a_k(x,R),\,Y_k)}\]

is a Poisson process on \((0,\infty)\times\mathcal Y\) with intensity
\(\mathrm{Leb}\otimes P_x\).

\emph{Proof.} By (P1) the points \((T_k,Y_k)\) with \(r_x(Y_k)>0\) form
a Poisson process with intensity \(\mathrm{Leb}\otimes P_Y\) restricted
to \(C_x=\{(t,y):r_x(y)>0\}\). \(\Pi_x\) is its image under
\(g_x(t,y)=(t/r_x(y),y)\). For \(s>0\) and a Borel set
\(B\subset\mathcal Y\) the image measure of \((0,s]\times B\) is

\[(\mathrm{Leb}\otimes P_Y)\big\{(t,y)\in C_x:\ t\le s\,r_x(y),\ y\in B\big\}=\int_Bs\,r_x(y)\,P_Y(dy)=s\,P_x(B).\]

The sets \((0,s]\times B\) form a class closed under finite
intersections that generates the product \(\sigma\)-field, and
\((0,\infty)\times\mathcal Y\) is the union of the sets
\((0,n]\times\mathcal Y\), of finite measure. So the image measure is
\(\mathrm{Leb}\otimes P_x\), which is \(\sigma\)-finite and has no
atoms, and (P2) applies. \(\square\)

\textbf{Lemma 4.3 (the first point).} Fix \(x\in\mathcal X\) and write
\(a_k=a_k(x,R)\). Almost surely there is an index \(k\) with \(a_k<a_j\)
for all \(j\ne k\), so that \(K(x,R)\) is this index. Moreover
\(a_{K(x,R)}\sim\mathrm{Exp}(1)\) and \(Y_{K(x,R)}\sim P_x\).

\emph{Proof.} For \(s>0\) and Borel \(B\subset\mathcal Y\) let
\(N(s,B)=\Pi_x((0,s]\times B)\) be the number of indices \(k\) with
\(a_k\le s\) and \(Y_k\in B\). By Lemma 4.2, \(N(s,B)\) is Poisson with
mean \(sP_x(B)\), and counts of disjoint sets are independent. We first
show that the following hold almost surely.

(i) \(N(s,\mathcal Y)<\infty\) for every \(s\): it is Poisson with mean
\(s\) for each integer \(s\).

(ii) \(a_k<\infty\) for some \(k\):
\(\Pr(N(s,\mathcal Y)=0)=e^{-s}\to0\).

(iii) No two indices \(j\ne k\) have \(a_j=a_k<\infty\). Indeed, if
\(a_j=a_k\le s\) for an integer \(s\), then for every \(m\) one of the
\(s2^m\) intervals \(((i-1)2^{-m},i2^{-m}]\), \(i\le s2^m\), contains
\(a_k\) for at least two indices. The number of indices in such an
interval is Poisson with mean \(2^{-m}\), and a Poisson variable with
mean \(\lambda\) is at least \(2\) with probability at most
\(\lambda^2/2\). So the probability is at most
\(s2^m\cdot2^{-2m}/2\to0\) as \(m\to\infty\).

On the event where (i) to (iii) hold, \(\inf_ka_k\) is finite by (ii),
is attained by (i) and is attained once by (iii); the minimizer is then
strictly smaller than every other \(a_j\), including those equal to
\(\infty\). This proves the first statement.

For the laws, fix a Borel set \(B\) with \(p=P_x(B)\), and let
\(\Theta_B=\inf\{a_k:Y_k\in B\}\) and
\(\Theta_{B^c}=\inf\{a_k:Y_k\notin B\}\), with \(\inf\emptyset=\infty\).
By (i) these infima are attained when finite, so
\(\{\Theta_B>s\}=\{N(s,B)=0\}\) and
\(\{\Theta_{B^c}>s'\}=\{N(s',B^c)=0\}\) almost surely. These two counts
are independent, with \(\Pr(N(s,B)=0)=e^{-sp}\) and
\(\Pr(N(s',B^c)=0)=e^{-s'(1-p)}\). So \(\Theta_B\) and \(\Theta_{B^c}\)
are independent, exponential with rates \(p\) and \(1-p\) (a rate \(0\)
meaning that the variable is infinite). Almost surely
\(a_{K(x,R)}=\min(\Theta_B,\Theta_{B^c})\), and \(Y_{K(x,R)}\in B\) if
and only if \(\Theta_B<\Theta_{B^c}\). Hence, for \(p>0\),

\[\Pr\big(a_{K(x,R)}>s,\ Y_{K(x,R)}\in B\big)=\Pr\big(\Theta_B>s,\ \Theta_{B^c}>\Theta_B\big)=\int_s^\infty pe^{-pt}e^{-(1-p)t}\,dt=p\,e^{-s},\]

and the same holds trivially for \(p=0\). Taking \(B=\mathcal Y\) gives
\(a_{K(x,R)}\sim\mathrm{Exp}(1)\), and \(s=0\) gives
\(Y_{K(x,R)}\sim P_x\). \(\square\)

\textbf{Lemma 4.4 (the representation).} (a) The maps
\(K:\mathcal X\times\mathcal W\to\mathbb N\) and
\(f:\mathcal X\times\mathcal W\to\mathcal Y\) are measurable.

(b) \((R,f)\) is a functional representation of \((X,Y)\): with
\(Y=f(X,R)\) we have \((X,Y)\sim P_{XY}\).

(c) Write \(K=K(X,R)\). Then \(\ln T_K\) is integrable and
\(\mathbb E\ln T_K=I-\gamma\).

\emph{Proof.} (a) Each \(a_k\) is a measurable map into \((0,\infty]\).
For \(k\ge2\), \(\{K=k\}=\bigcap_{j\ne k}\{a_k<a_j\}\) is a countable
intersection of measurable sets, and \(\{K=1\}\) is the complement of
the union of these. For Borel \(B\),
\(f^{-1}(B)=\bigcup_k(\{K=k\}\cap\{y_k\in B\})\).

(b) and (c). Let \(\Theta=a_K(X,R)\), the first arrival time of the
image process; given \(X=x\) it is the variable
\(\min(\Theta_B,\Theta_{B^c})\) of the proof of Lemma 4.3. Since \(X\)
and \(R\) are independent, Lemma 4.3 and Fubini's theorem give:
conditionally on \(X=x\), \(Y=Y_{K(x,R)}\) has law \(P_x\) and
\(\Theta\) has law \(\mathrm{Exp}(1)\). By Lemma 4.1 the first statement
is \((X,Y)\sim P_{XY}\), and the second gives
\(\Theta\sim\mathrm{Exp}(1)\). Almost surely \(\Theta<\infty\), so
\(r_X(Y)>0\) and \(T_K=\Theta\,r_X(Y)\), that is

\[\ln T_K=\ln\Theta+\ln r_X(Y).\]

By (F1), \(\ln\Theta\) is integrable with mean \(-\gamma\). By (4.1) and
\(I<\infty\), \(\ln r_X(Y)\) is integrable with mean \(I\). \(\square\)

\subsection{4.3 A code on the index}\label{a-code-on-the-index}

\textbf{Lemma 4.5 (cross-entropy bound).} For every \(w\in\mathcal W\)
and every probability vector \(q\) on \(\mathbb N\),

\[H\big(\varphi_w(X)\big)\ \le\ H\big(K(X,w)\big)\ \le\ \mathbb E\Big[\ln\frac1{q(K(X,w))}\Big],\]

where the expectation is over \(X\sim P_X\) and \(\ln(1/0)=\infty\).

\emph{Proof.} \(\varphi_w(X)=y_{K(X,w)}\) is a function of the
\(\mathbb N\)-valued variable \(K(X,w)\). Both inequalities are in (F4).
\(\square\)

\textbf{Lemma 4.6.} \(S=\sum_{k\ge1}T_k^{-1/\beta}\) satisfies
\(0<S<\infty\) almost surely.

\emph{Proof.} By the strong law of large numbers \(T_k/k\to1\) almost
surely, so \(T_k\ge k/2\) for all large \(k\), and
\(\sum_k(k/2)^{-1/\beta}<\infty\) because \(1/\beta>1\). \(\square\)

\textbf{Lemma 4.7 (minimum of independent exponentials).} Let
\(\lambda_k>0\) with \(\lambda=\sum_k\lambda_k<\infty\), and let
\(U_k\sim\mathrm{Exp}(\lambda_k)\) be independent. Then
\(\inf_kU_k\sim\mathrm{Exp}(\lambda)\).

\emph{Proof.} For \(u\ge0\),
\(\Pr(U_k>u\ \text{for all }k)=\prod_ke^{-\lambda_ku}=e^{-\lambda u}\).
Since
\(\{\inf_kU_k>u\}\subset\{U_k>u\ \text{for all }k\}\subset\{\inf_kU_k\ge u\}\),
we get \(\Pr(\inf_kU_k>u)\le e^{-\lambda u}\le\Pr(\inf_kU_k\ge u)\) for
every \(u\). Applying the second inequality at \(u'>u\) and letting
\(u'\) decrease to \(u\) gives \(\Pr(\inf_kU_k>u)\ge e^{-\lambda u}\).
\(\square\)

\textbf{Lemma 4.8 (the log-moment of the normalizer).} \(\ln S\) is
integrable and

\[\mathbb E\ln S=\frac{\ln\Gamma(1-\beta)+\gamma}{\beta}-\gamma.\]

\emph{Proof.} Let \(V_1,V_2,\dots\) be independent \(\mathrm{Exp}(1)\)
variables, independent of \((T_k)\). They are an auxiliary device: \(S\)
is a function of \((T_k)\) alone. Put

\[M'=\inf_kV_kT_k^{1/\beta},\qquad M=\inf_kT_kV_k^{\beta}.\]

Since \(t\mapsto t^{1/\beta}\) is increasing and continuous,
\(M'=M^{1/\beta}\).

First, conditionally on \((T_k)\) the variables \(V_kT_k^{1/\beta}\) are
independent and exponential with rates \(T_k^{-1/\beta}\), whose sum is
\(S<\infty\). By Lemma 4.7, conditionally on \((T_k)\) the variable
\(M'\) is \(\mathrm{Exp}(S)\), so \(\Xi=S\,M'\) is \(\mathrm{Exp}(1)\)
conditionally on \((T_k)\), and therefore unconditionally.

Second, by (P3) and (P4) the points \((T_k,V_k)\) form a Poisson process
on \((0,\infty)^2\) with intensity
\(\mathrm{Leb}\otimes\mathrm{Exp}(1)\). Under the map
\((t,v)\mapsto tv^\beta\) the image measure of \((0,s]\) is

\[\int_0^\infty\mathrm{Leb}\{t:\ t\le s\,v^{-\beta}\}\,e^{-v}\,dv=s\int_0^\infty v^{-\beta}e^{-v}\,dv=s\,\Gamma(1-\beta),\]

which is finite because \(\beta<1\). So the image measure is
\(\Gamma(1-\beta)\) times Lebesgue measure, which is \(\sigma\)-finite
and has no atoms, and by (P2) the points \(T_kV_k^\beta\) form a Poisson
process on \((0,\infty)\) of rate \(\Gamma(1-\beta)\). Each bounded
interval contains finitely many of them almost surely, so \(M\) is their
minimum and
\(\Pr(M>s)=\Pr(\text{no point in }(0,s])=e^{-\Gamma(1-\beta)s}\). That
is, \(M\sim\mathrm{Exp}(\Gamma(1-\beta))\).

Combining, almost surely

\[\ln S=\ln\Xi-\ln M'=\ln\Xi-\frac1\beta\ln M.\]

This is an identity between random variables, and no independence
between \(\Xi\) and \(M\) is needed. By (F1) both terms on the right are
integrable, with \(\mathbb E\ln\Xi=-\gamma\) and
\(\mathbb E\ln M=-\gamma-\ln\Gamma(1-\beta)\). \(\square\)

\textbf{Proposition 4.9 (upper bound).} The representation (4.2), which
does not depend on \(\beta\), satisfies
\(H(Y\mid R)\le(I+L(\beta))/\beta\) for every \(\beta\in(0,1)\).
Consequently

\[H^*(X\to Y)\ \le\ H(Y\mid R)\ \le\ F(I(X;Y))\]

for every pair on Polish spaces with \(I(X;Y)<\infty\).

\emph{Proof.} For \(w=((t_k),(y_k))\in\mathcal W\) let
\(S(w)=\sum_jt_j^{-1/\beta}\), and define a probability vector \(q_w\)
on \(\mathbb N\) by \(q_w(k)=t_k^{-1/\beta}/S(w)\) if \(S(w)<\infty\)
and \(q_w(k)=2^{-k}\) otherwise. By Lemma 4.5, for every \(w\),

\[H\big(\varphi_w(X)\big)\le\int\ln\frac1{q_w(K(x,w))}\,P_X(dx).\]

The left side is measurable in \(w\) by Lemma 2.2. The integrand on the
right is nonnegative and jointly measurable in \((x,w)\) by Lemma
4.4(a), so the right side is measurable in \(w\), and by Tonelli's
theorem its integral against \(P_R\) is \(\mathbb E[\ln(1/q_R(K))]\)
with \(K=K(X,R)\). Integrating the inequality against \(P_R\) and using
(2.1),

\[H(Y\mid R)\le\mathbb E\Big[\ln\frac1{q_R(K)}\Big]=\mathbb E\Big[\frac1\beta\ln T_K+\ln S\Big],\]

where the equality holds because \(S<\infty\) almost surely (Lemma 4.6).
Both \(\ln T_K\) and \(\ln S\) are integrable (Lemmas 4.4(c) and 4.8),
so the expectation splits:

\[H(Y\mid R)\le\frac{I-\gamma}{\beta}+\frac{\ln\Gamma(1-\beta)+\gamma}{\beta}-\gamma=\frac{I+\ln\Gamma(1-\beta)-\gamma\beta}{\beta}=\frac{I+L(\beta)}{\beta}.\]

The left side does not depend on \(\beta\); taking the infimum over
\(\beta\) gives the second statement. \(\square\)

\textbf{Remark 4.10 (a vanishing bound that follows from a published
theorem).} Yehudayoff {[}15{]} considers laws \(P\), \(Q\) on a finite
set with \(D(Q\,\|\,P)<\infty\) and the index of the Poisson race, which
is the index \(K\) of Section 4.2 for a single input with \(P_Y=P\) and
\(P_x=Q\). His theorem states that there is a simulator whose index
\(K'\) satisfies \(\mathbb E\log_2K'\le D(Q\,\|\,P)+1.45\,\|Q-P\|_1\),
with \(D\) in bits, where \(\|Q-P\|_1\) is the sum of the absolute
differences. The simulator in his proof is the Poisson race (the Lemma
of his Section 3.1), and for its index \(K\) the proof ends with the
constant \(1/\ln2\) in place of \(1.45\); so in nats
\(\mathbb E\ln K\le D(Q\,\|\,P)+\|Q-P\|_1\). That paper states no bound
on a conditional entropy and nothing in terms of mutual information. The
following short consequence is our inference. Let \((X,Y)\) be
finite-valued with \(I=I(X;Y)\), and apply the theorem for each \(x\)
with \(P=P_Y\) and \(Q=P_x\). Averaging over \(x\), Pinsker's inequality
\(\|Q-P\|_1\le\sqrt{2D(Q\,\|\,P)}\) and Jensen's inequality give
\(\mathbb E\ln K\le I+\sqrt{2I}\) for \(K=K(X,R)\). Lemma 4.5 with the
fixed vector \(q(k)=k^{-\lambda}/\zeta(\lambda)\), integrated over
\(R\), then gives

\[H^*(X\to Y)\ \le\ \inf_{\lambda>1}\Big[\lambda\big(I+\sqrt{2I}\big)+\ln\zeta(\lambda)\Big].\]

This bound tends to \(0\) as \(I\to0\): for \(\lambda\ge2\),
\(\ln\zeta(\lambda)\le\zeta(\lambda)-1\le2^{-\lambda}+\int_2^\infty t^{-\lambda}\,dt\le3\cdot2^{-\lambda}\),
so with \(v=I+\sqrt{2I}\le1/4\) and \(\lambda=\log_2(1/v)\) the bound is
at most \(v\log_2(1/v)+3v\), which is of order \(\sqrt I\ln(1/I)\). Its
values at \(I=10^{-6}\), \(10^{-4}\), \(0.01\) and \(0.05\) are 0.0147,
0.1025, 0.6378 and 1.2017 nats (our computation), where \(F(I)\) is
0.0018, 0.0182, 0.186 and 0.431. So an upper bound in \(I\) alone that
vanishes as \(I\to0\) follows from published work, and Proposition 4.9
is not the first such bound. What Theorem 1.1 adds at small \(I\) is the
exact value.

\section{5. Lower bound}\label{lower-bound}

We construct, for every \(I_0>0\) and \(\varepsilon>0\), a finite-valued
pair with \(I(X;Y)=I_0\) exactly and
\(H^*(X\to Y)>F(I_0)-2\varepsilon\).

\subsection{5.1 The dual inequality}\label{the-dual-inequality}

\textbf{Lemma 5.1 (max-stability).} Let \(G_1,\dots,G_n\) be independent
standard Gumbel variables and \(c_1,\dots,c_n\) real numbers. Then
\(\max_i(G_i+c_i)-\ln\sum_ie^{c_i}\) is a standard Gumbel variable.

\emph{Proof.}
\(\Pr(\max_i(G_i+c_i)\le g)=\prod_i\exp(-e^{-(g-c_i)})=\exp(-e^{-g}\sum_ie^{c_i})\).
\(\square\)

\textbf{The source.} Let \(G_1,\dots,G_n\) be independent standard
Gumbel variables. Let \(\mathcal Q\) be a finite partition of
\(\mathbb R\) into intervals of positive length; write \(\mathcal C\)
for its set of cells and \(\mathcal Q(g)\) for the cell containing
\(g\). Every cell has positive probability under the Gumbel law. For
\(c\in\mathcal C\) let

\[a(c)=\mathbb E[G_1\mid \mathcal Q(G_1)=c]-\gamma,\]

which is finite because \(\mathbb E|G_1|<\infty\). Let
\(X=(X_1,\dots,X_n)\) with \(X_i=\mathcal Q(G_i)\), a random element of
the finite set \(\mathcal C^n\), and \(A_i=a(X_i)\). The variables
\(A_i\) are bounded, since \(\mathcal C\) is finite.

The next lemma is a quantized form of an inequality that is known for
Gumbel variables themselves {[}16, 20{]}; see Section 1.5.

\textbf{Lemma 5.2 (dual inequality).} Let
\(\varphi:\mathcal C^n\to\{1,\dots,n\}\) be any map, \(J=\varphi(X)\),
and let \(p\) be the law of \(J\). Then

\[\mathbb EA_J\le H(p).\]

\emph{Proof.} Almost surely \(p_J>0\), so

\[G_J+\ln p_J\ \le\ \max_{i:\,p_i>0}(G_i+\ln p_i).\]

By Lemma 5.1 the right side is a standard Gumbel variable, because
\(\sum_{i:p_i>0}p_i=1\); its mean is \(\gamma\) by (F2). The variable
\(G_J\) is integrable, since \(|G_J|\le\sum_i|G_i|\), and \(\ln p_J\) is
bounded with \(\mathbb E\ln p_J=-H(p)\). Taking expectations,
\(\mathbb EG_J-H(p)\le\gamma\). On the other hand \(J\) is a function of
\(X\), so

\[\mathbb EG_J=\sum_j\mathbb E\big[G_j\mathbf 1\{J=j\}\big]=\sum_j\mathbb E\big[\mathbb E[G_j\mid X]\,\mathbf 1\{J=j\}\big]=\sum_j\mathbb E\big[(A_j+\gamma)\mathbf 1\{J=j\}\big]=\mathbb EA_J+\gamma,\]

where \(\mathbb E[G_j\mid X]=\mathbb E[G_j\mid X_j]=A_j+\gamma\) because
the pairs \((G_i,X_i)\) are independent. The two displays give the
claim. \(\square\)

\textbf{Proposition 5.3 (converse).} Let \(X\) be the source above and
let \(Y\) be a random variable with values in \(\{1,\dots,n\}\), jointly
distributed with \(X\). Then every functional representation \((R,f)\)
of \((X,Y)\) has \(H(Y\mid R)\ge\mathbb EA_Y\). Hence

\[H^*(X\to Y)\ \ge\ \rho:=\mathbb EA_Y=\sum_{x,i}\Pr(X=x,Y=i)\,a(x_i),\]

a quantity that depends only on the joint law of \((X,Y)\).

\emph{Proof.} For each \(w\), \(\varphi_w\) is a map from
\(\mathcal C^n\) to \(\{1,\dots,n\}\), so Lemma 5.2 gives
\(H(\varphi_w(X))\ge\mathbb E[A_{\varphi_w(X)}]=\sum_x\Pr(X=x)\,a(x_{\varphi_w(x)})\).
Both sides are measurable in \(w\) (Lemma 2.2, and measurability of
\(f\)) and the right side is bounded. Integrating against \(P_R\) and
using the independence of \(X\) and \(R\),
\(H(Y\mid R)\ge\mathbb E[A_{f(X,R)}]\). Since \((X,f(X,R))\sim P_{XY}\),
the right side is \(\mathbb EA_Y\). \(\square\)

\textbf{Remark 5.4 (without the functional constraint).} In the setting
of Proposition 5.3 let \(S\) be any random element that is independent
of \(X\) and jointly distributed with \((X,Y)\); \(Y\) need not be a
function of \((X,S)\). Then \(H(Y\mid S)\ge\rho\), where \(H(Y\mid S)\)
is the expected entropy of a regular conditional law of \(Y\) given
\(S\). Indeed, let \(\pi_s\) be a regular conditional law of \((X,Y)\)
given \(S=s\); for \(P_S\)-almost every \(s\) its first marginal is
\(P_X\), by independence. For such \(s\) let
\(\theta_s(i\mid x)=\pi_s(x,i)/\Pr(X=x)\) and
\(\alpha_s(\varphi)=\prod_x\theta_s(\varphi(x)\mid x)\) for maps
\(\varphi:\mathcal C^n\to\{1,\dots,n\}\). Then \(\alpha_s\) is a
probability vector on the set of maps with
\(\sum_\varphi\alpha_s(\varphi)\mathbf 1\{\varphi(x)=i\}=\theta_s(i\mid x)\),
so the second marginal of \(\pi_s\) is the mixture
\(\sum_\varphi\alpha_s(\varphi)p_\varphi\), where \(p_\varphi\) is the
law of \(\varphi(X)\). By concavity of entropy and Lemma 5.2,

\[H\Big(\sum_\varphi\alpha_s(\varphi)p_\varphi\Big)\ \ge\ \sum_\varphi\alpha_s(\varphi)H(p_\varphi)\ \ge\ \sum_\varphi\alpha_s(\varphi)\sum_x\Pr(X=x)\,a(x_{\varphi(x)})=\sum_{x,i}\pi_s(x,i)\,a(x_i).\]

Integrating over \(s\) gives \(H(Y\mid S)\ge\mathbb EA_Y=\rho\). So the
lower bound of this section holds for the quantity \(H_{\mathrm c}^*\)
of Remark 2.4 without appeal to {[}3, Proposition 3{]}.

\subsection{5.2 Tilted channels}\label{tilted-channels}

For \(\beta\ge0\) and \(x\in\mathcal C^n\) let

\[Z_\beta(x)=\sum_{j=1}^ne^{\beta a(x_j)},\qquad\tau_\beta(i\mid x)=\frac{e^{\beta a(x_i)}}{Z_\beta(x)},\qquad\Lambda_n(\beta)=\mathbb E\ln Z_\beta(X),\]

and let \(Y\) have conditional law
\(\Pr(Y=i\mid X=x)=\tau_\beta(i\mid x)\). Write
\(\rho_n(\beta)=\mathbb EA_Y\) and \(I_n(\beta)=I(X;Y)\) for this pair.
The dependence on \(\mathcal Q\) is not shown in the notation.

\textbf{Lemma 5.5 (properties of the tilted channel).} (a) \(Y\) is
uniform on \(\{1,\dots,n\}\).

(b) \(\Lambda_n\) is finite, convex and infinitely differentiable on
\(\mathbb R\), and \(\rho_n(\beta)=\Lambda_n'(\beta)\).

(c) \(I_n(\beta)=\beta\Lambda_n'(\beta)-\Lambda_n(\beta)+\ln n\).

(d) \(\rho_n\) and \(I_n\) are continuous and nondecreasing on
\([0,\infty)\), and \(I_n(0)=0\).

\emph{Proof.} (a) Let \(\sigma\) be a permutation of \(\{1,\dots,n\}\)
and \(x^\sigma=(x_{\sigma(1)},\dots,x_{\sigma(n)})\). The coordinates of
\(X\) are independent and identically distributed, so \(X^\sigma\) has
the law of \(X\); and
\(\tau_\beta(i\mid x^\sigma)=\tau_\beta(\sigma(i)\mid x)\) by the
definition. Hence
\(\Pr(Y=i)=\mathbb E\tau_\beta(i\mid X)=\mathbb E\tau_\beta(i\mid X^\sigma)=\mathbb E\tau_\beta(\sigma(i)\mid X)=\Pr(Y=\sigma(i))\)
for every \(\sigma\).

(b) \(X\) takes finitely many values, so \(\Lambda_n\) is a finite sum,
with positive weights, of functions
\(\beta\mapsto\ln\sum_je^{\beta a_j}\). Each is convex and infinitely
differentiable, with derivative
\(\sum_ja_je^{\beta a_j}/\sum_je^{\beta a_j}\). Therefore
\(\Lambda_n'(\beta)=\mathbb E\big[\sum_iA_i\tau_\beta(i\mid X)\big]=\mathbb E\big[\mathbb E[A_Y\mid X]\big]=\rho_n(\beta)\).

(c) By (a), \(H(Y)=\ln n\). Also
\(H(Y\mid X)=-\mathbb E\sum_i\tau_\beta(i\mid X)\ln\tau_\beta(i\mid X)=-\mathbb E\sum_i\tau_\beta(i\mid X)(\beta A_i-\ln Z_\beta(X))=-\beta\rho_n(\beta)+\Lambda_n(\beta)\),
and \(I(X;Y)=H(Y)-H(Y\mid X)\).

(d) \(\rho_n'=\Lambda_n''\ge0\) by convexity, and by (c)
\(I_n'(\beta)=\beta\Lambda_n''(\beta)\ge0\) for \(\beta\ge0\). At
\(\beta=0\), \(\Lambda_n(0)=\ln n\), so \(I_n(0)=0\). \(\square\)

\subsection{5.3 The two limits}\label{the-two-limits}

The next lemma is the one-dimensional case of Rockafellar {[}12, Theorem
25.7{]}: convex functions that converge pointwise on an open convex set
to a differentiable limit have converging gradients. We include the
short proof.

\textbf{Lemma 5.6 (convergence of derivatives).} Let
\(U\subset\mathbb R\) be an open interval and let \(v_n\) and \(v\) be
convex and differentiable on \(U\), with \(v_n\to v\) pointwise on
\(U\). Then \(v_n'\to v'\) pointwise on \(U\).

\emph{Proof.} Fix \(\beta\in U\) and \(h>0\) with \(\beta\pm h\in U\).
By convexity,

\[\frac{v_n(\beta)-v_n(\beta-h)}h\ \le\ v_n'(\beta)\ \le\ \frac{v_n(\beta+h)-v_n(\beta)}h.\]

Letting \(n\to\infty\), every limit point of \(v_n'(\beta)\) lies
between \((v(\beta)-v(\beta-h))/h\) and \((v(\beta+h)-v(\beta))/h\).
Both tend to \(v'(\beta)\) as \(h\to0\). \(\square\)

\textbf{Lemma 5.7 (many outputs, fixed partition).} Fix \(\mathcal Q\)
and let \(L_{\mathcal Q}(\beta)=\ln\mathbb Ee^{\beta A_1}\), a convex
and infinitely differentiable function on \(\mathbb R\). For every
\(\beta>0\), as \(n\to\infty\),

\[\Lambda_n(\beta)-\ln n\to L_{\mathcal Q}(\beta),\qquad\rho_n(\beta)\to L_{\mathcal Q}'(\beta),\qquad I_n(\beta)\to\iota_{\mathcal Q}(\beta):=\beta L_{\mathcal Q}'(\beta)-L_{\mathcal Q}(\beta).\]

\emph{Proof.} Realize the sources for all \(n\) on one probability space
from an infinite sequence \(G_1,G_2,\dots\) of independent standard
Gumbel variables; \(\Lambda_n\), \(\rho_n\) and \(I_n\) depend only on
the laws. Let \(b=\max_c|a(c)|\). The variables \(e^{\beta A_j}\) are
independent, identically distributed and lie in
\([e^{-|\beta|b},e^{|\beta|b}]\). By the strong law of large numbers
\(n^{-1}\sum_{j\le n}e^{\beta A_j}\to\mathbb Ee^{\beta A_1}\) almost
surely, and the logarithm of the left side is bounded by \(|\beta|b\).
By bounded convergence,
\(\Lambda_n(\beta)-\ln n=\mathbb E\ln\big(n^{-1}\sum_{j\le n}e^{\beta A_j}\big)\to L_{\mathcal Q}(\beta)\),
for every real \(\beta\). The functions \(\Lambda_n-\ln n\) are convex
and differentiable (Lemma 5.5(b)), and \(L_{\mathcal Q}\) is a cumulant
generating function of a bounded variable, hence convex and infinitely
differentiable. Lemma 5.6 on \(U=(0,\infty)\) gives
\(\rho_n=\Lambda_n'\to L_{\mathcal Q}'\), and the limit of \(I_n\)
follows from Lemma 5.5(c). \(\square\)

\textbf{Lemma 5.8 (refining the partition).} For \(m\ge1\) let
\(\mathcal Q_m\) be the partition of \(\mathbb R\) into the cells
\([-m+(i-1)2^{-m},-m+i2^{-m})\), \(1\le i\le m2^{m+1}\), and the two
unbounded cells \((-\infty,-m)\) and \([m,\infty)\). Then for every
\(\beta\in(0,1)\), as \(m\to\infty\),

\[L_{\mathcal Q_m}(\beta)\to L(\beta),\qquad L_{\mathcal Q_m}'(\beta)\to L'(\beta),\qquad \iota_{\mathcal Q_m}(\beta)\to\iota(\beta).\]

\emph{Proof.} Write
\(A^{(m)}=\mathbb E[G_1\mid \mathcal Q_m(G_1)]-\gamma\) for the variable
\(A_1\) of the partition \(\mathcal Q_m\). If \(m>|G_1|\) then \(G_1\)
lies in a bounded cell, of width \(2^{-m}\), and the conditional mean
lies in the closure of that cell, so
\(|A^{(m)}-(G_1-\gamma)|\le2^{-m}\). Hence \(A^{(m)}\to G_1-\gamma\) at
every point of the probability space. Let \(0<\beta<1\). By the
conditional Jensen inequality,
\(e^{\beta A^{(m)}}\le\mathbb E[e^{\beta(G_1-\gamma)}\mid \mathcal Q_m(G_1)]\),
so

\[\mathbb Ee^{\beta A^{(m)}}\le\mathbb Ee^{\beta(G_1-\gamma)}=e^{-\beta\gamma}\Gamma(1-\beta)=e^{L(\beta)},\]

which is finite because \(\beta<1\). By Fatou's lemma,
\(\liminf_m\mathbb Ee^{\beta A^{(m)}}\ge\mathbb Ee^{\beta(G_1-\gamma)}=e^{L(\beta)}\).
So \(L_{\mathcal Q_m}(\beta)\to L(\beta)\) on \((0,1)\). The functions
\(L_{\mathcal Q_m}\) and \(L\) are convex and differentiable on
\((0,1)\), so Lemma 5.6 on \(U=(0,1)\) gives \(L_{\mathcal Q_m}'\to L'\)
there, and the third limit follows. \(\square\)

\subsection{5.4 Exactly prescribed mutual
information}\label{exactly-prescribed-mutual-information}

\textbf{Proposition 5.9 (lower bound).} For every \(I_0>0\) and every
\(\varepsilon>0\) there is a finite-valued pair \((X,Y)\) with
\(I(X;Y)=I_0\) and \(H^*(X\to Y)>F(I_0)-2\varepsilon\).

\emph{Proof.} The choices are made in the following order.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Let \(\beta_0\in(0,1)\) be the solution of \(\iota(\beta_0)=I_0\)
  (Lemma 3.1), so that \(F(I_0)=L'(\beta_0)\) (Proposition 3.2).
\item
  Choose \(\beta_-\) and \(\beta_+\) with
  \(0<\beta_-<\beta_0<\beta_+<1\) and
  \(L'(\beta_-)>L'(\beta_0)-\varepsilon\); this is possible because
  \(L'\) is continuous. Since \(\iota\) is strictly increasing,
  \(\iota(\beta_-)<I_0<\iota(\beta_+)\).
\item
  By Lemma 5.8 at the two points \(\beta_-\) and \(\beta_+\), choose
  \(m\) such that \(\mathcal Q=\mathcal Q_m\) satisfies
  \(L_{\mathcal Q}'(\beta_-)>L'(\beta_-)-\varepsilon/2\) and
  \(\iota_{\mathcal Q}(\beta_-)<I_0<\iota_{\mathcal Q}(\beta_+)\).
\item
  With this \(\mathcal Q\) fixed, by Lemma 5.7 at the two points
  \(\beta_-\) and \(\beta_+\), choose \(n\) such that
  \(\rho_n(\beta_-)>L_{\mathcal Q}'(\beta_-)-\varepsilon/2\) and
  \(I_n(\beta_-)<I_0<I_n(\beta_+)\).
\item
  With \(\mathcal Q\) and \(n\) fixed, \(I_n\) is continuous (Lemma
  5.5(d)), so by the intermediate value theorem there is
  \(\beta'\in(\beta_-,\beta_+)\) with \(I_n(\beta')=I_0\).
\end{enumerate}

Let \((X,Y)\) be the source of Section 5.1 and the tilted channel of
Section 5.2 with this \(\mathcal Q\), \(n\) and \(\beta'\). Then \(X\)
takes values in the finite set \(\mathcal C^n\) and \(Y\) in
\(\{1,\dots,n\}\), and \(I(X;Y)=I_n(\beta')=I_0\). Since \(\rho_n\) is
nondecreasing (Lemma 5.5(d)),

\[\rho_n(\beta')\ \ge\ \rho_n(\beta_-)\ >\ L_{\mathcal Q}'(\beta_-)-\frac\varepsilon2\ >\ L'(\beta_-)-\varepsilon\ >\ L'(\beta_0)-2\varepsilon=F(I_0)-2\varepsilon,\]

and \(H^*(X\to Y)\ge\rho_n(\beta')\) by Proposition 5.3. \(\square\)

\section{6. The two bounds agree; the supremum is not
attained}\label{the-two-bounds-agree-the-supremum-is-not-attained}

\emph{Proof of Theorem 1.1.} Let \(I>0\). By Proposition 4.9 every
finite-valued pair with \(I(X;Y)=I\) has \(H^*(X\to Y)\le F(I)\), and by
Proposition 5.9 there are such pairs with
\(H^*(X\to Y)>F(I)-2\varepsilon\) for every \(\varepsilon>0\). So the
supremum is \(F(I)\). The statements about \(\beta_0\) are Proposition
3.2(a). If \(I(X;Y)=0\) then \(X\) and \(Y\) are independent, and the
representation \(R\sim P_Y\), \(f(x,w)=w\) has \(H(\varphi_w(X))=0\) for
every \(w\), so \(H^*(X\to Y)=0=F(0)\) (Proposition 3.2(b)). The bound
for pairs on Polish spaces is Proposition 4.9, and the last remaining
statement is Proposition 6.1. \(\square\)

\textbf{Proposition 6.1 (the supremum is not attained).} Let \(Y\) take
finitely many values and let \(X\) be a random element of a Polish space
with \(I:=I(X;Y)>0\). Then \(H^*(X\to Y)<F(I)\).

\emph{Proof.} Let \(\mathcal Y\) be the finite set of values of \(Y\).
We use the construction of Section 4.2; here \(I\le H(Y)<\infty\). For
\(w=((t_k),(y_k))\in\mathcal W\) let \(\mathcal K_1(w)\) be the set of
indices \(k\) such that \(y_j\ne y_k\) for all \(j<k\) (the first
occurrence of each mark). We claim that \(K(x,w)\in\mathcal K_1(w)\) for
all \(x\) and \(w\). If \(K(x,w)=1\) this is clear. Otherwise
\(k=K(x,w)\) has \(a_k(x,w)<a_j(x,w)\) for all \(j\ne k\), in particular
\(a_k(x,w)<\infty\). If \(k\) were not in \(\mathcal K_1(w)\) there
would be \(j<k\) with \(y_j=y_k\), hence \(r_x(y_j)=r_x(y_k)>0\) and
\(t_j<t_k\), so \(a_j(x,w)<a_k(x,w)\), a contradiction.

Fix \(\beta\in(0,1)\) and let
\(S'(w)=\sum_{k\in\mathcal K_1(w)}t_k^{-1/\beta}\). Define
\(q'_w(k)=t_k^{-1/\beta}/S'(w)\) for \(k\in\mathcal K_1(w)\) and
\(q'_w(k)=0\) otherwise, when \(S(w)<\infty\), and \(q'_w=q_w\) as in
Proposition 4.9 otherwise. Repeating the proof of Proposition 4.9 with
\(q'_w\) in place of \(q_w\) gives

\[H(Y\mid R)\le\frac1\beta\mathbb E\ln T_K+\mathbb E\ln S'=\frac{I+L(\beta)}{\beta}-\mathbb E\ln\frac S{S'},\]

provided \(\ln S'\) is integrable. It is: the index \(1\) always belongs
to \(\mathcal K_1\), so \(T_1^{-1/\beta}\le S'\le S\) and
\(-\beta^{-1}\ln T_1\le\ln S'\le\ln S\), and both bounds are integrable
by (F1) and Lemma 4.8. Finally, \(\mathcal Y\) is finite, so among the
first \(|\mathcal Y|+1\) indices two carry the same mark, and the later
of them is not in \(\mathcal K_1\). Hence \(S'<S\) and \(\ln(S/S')>0\)
almost surely, so \(\mathbb E\ln(S/S')>0\). Taking \(\beta=\beta_0\)
gives \(H^*(X\to Y)\le F(I)-\mathbb E\ln(S/S')<F(I)\). \(\square\)

\section{7. Numerical table and numerical
checks}\label{numerical-table-and-numerical-checks}

All values are in nats.

{\def\LTcaptype{none} 
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedright\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedright\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedright\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedright\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.2000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
\(I\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
published lower bound \(\kappa^{-1}(I)\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\(F(I)\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
tightest published upper bound
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
computed (floating point) lower bound \(\rho_n\le H^*\) of one finite
pair with this \(I\)
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
0.05 & 0.3504 & 0.43107 & 1.3101 & 0.43061 \\
0.5 & 1.3577 & 1.56153 & 2.0320 & 1.56041 \\
2 & 3.5052 & 3.80590 & 4.0402 & 3.79871 \\
5 & 7.0907 & 7.44376 & 7.5712 & 7.31788 \\
100 & 104.6602 & 105.07756 & 105.0870 & needs \(n>e^{100}\) \\
\end{longtable}
}

The fourth column is \(\kappa^{-1}(I+1-\gamma)\). For \(I<0.033\) the
other published bound, \(\kappa^{-1}(I)+1\), is smaller. The bound of
Remark 4.10, not tabulated, is 1.2017 at \(I=0.05\) and exceeds the
fourth column at the other values. The last column uses the channel of
Section 5.2 with \(n=10^7\) and 256 cells (255 equally spaced cut points
from \(-3\) to \(54.2\)), with \(\beta\) chosen so that \(I_n(\beta)\)
equals \(I\) to about \(10^{-11}\). It was computed by quadrature in
double precision, with no rigorous error bound. The theorem does not
depend on the table.

\textbf{Numerical checks.} No check uses the formula for \(F\) to
compute \(H^*\).

\begin{itemize}
\tightlist
\item
  Lemma 5.2 held over all maps \(\varphi\) in instances with up to
  65,536 maps.
\item
  Exact values of \(H^*\) never exceeded \(F\): by the linear program of
  Lemma 2.3 on channels with at most 12 inputs, by the exact value of
  Coban et al.~{[}8, Lemma 3{]} for two-input channels, and on the
  random-subset channels in the proof of {[}2, Theorem 10{]}.
\item
  Simulations of Lemma 4.8 and of the chain of Section 4 agreed with the
  formulas within Monte Carlo error.
\item
  On the channels of Section 5.2, on grids of partitions, of \(n\) up to
  \(10^{12}\) and of \(\beta\), \(\rho_n\) never exceeded \(F(I_n)\).
\end{itemize}

The largest ratio \(H^*/F\) reached by linear programming was about 0.8,
and replacing \(L\) by \(L/2\) or by \(K_{\mathrm e}\) in \(F\), which
makes the bound false, produced no violation on 266 random channels.
Checks of this kind cannot detect an error in \(F\). The largest ratio
reached by an exactly known value was 0.95, on the random-subset
channels of {[}2{]}, and this figure was not reproduced. The pairs of
Section 5.2 come close to \(F\) but carry only a lower bound on \(H^*\),
so near the envelope the upper bound rests on the proof in Section 4.

\section{8. Relation to applications}\label{relation-to-applications}

Bounds on \(H^*\) in terms of \(I\) alone are used in applications of
channel simulation, surveyed by Li {[}9{]}. Theorem and equation numbers
are those of Li's accepted manuscript of {[}9{]}. Everything in this
section assumes that Theorem 1.1 is correct.

\textbf{The strong functional representation lemma.} By {[}9, Theorem
13{]}, every pair has a functional representation with
\(H(Y\mid R)\le I+\log_2(I+2)+2\) bits, where \(I=I(X;Y)\) in bits. By
Proposition 4.9 the right side can be replaced by
\(F_{\mathrm{bits}}(I)=F(I\ln2)/\ln2\), and by Proposition 5.9 no
smaller function of \(I\) alone is valid for all finite pairs. For large
\(I\), \(F_{\mathrm{bits}}(I)=I+\log_2I+0.081+o(1)\), with the constant
found by Li {[}2{]}.

{\def\LTcaptype{none} 
\begin{longtable}[]{@{}llll@{}}
\toprule\noalign{}
\(I\) (bits) & \(F_{\mathrm{bits}}(I)\) & \(I+\log_2(I+2)+2\) &
difference \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
0.1 & 0.74 & 3.17 & 2.43 \\
1 & 2.75 & 4.58 & 1.84 \\
10 & 13.89 & 15.58 & 1.70 \\
100 & 106.82 & 108.67 & 1.85 \\
\end{longtable}
}

The difference lies between 1.66 and 3 bits on our grid (\(10^{-4}\) to
\(10^5\) bits). It tends to 3 bits as \(I\to0\) and to about 1.92 bits
as \(I\to\infty\). The bound of {[}9, Theorem 13{]} is not the tightest
published bound. Against the tightest published upper bounds (Section
1.2), the gain is 1 nat as \(I\to0\), 0.34 nats at \(I=1\) nat, 0.13
nats at \(I=5\) nats and below 0.01 nat for \(I\ge100\) nats. Against
the bound of Remark 4.10 the gain at small \(I\) is a factor of order
\(\ln(1/I)\). The cardinality bound in {[}9, Theorem 13{]} is not
addressed.

\textbf{Expected length.} Let \(\ell^*\) (written \(L^*\) in {[}9{]}) be
the least expected length of a prefix-free description of \(Y\) for a
decoder sharing the randomness. By {[}4, eq. (4){]} (see also {[}9, eq.
(3.2){]}), \(H^*\le\ell^*\le H^*+1\) in bits. So
\(\ell^*\le F_{\mathrm{bits}}(I)+1\) for every pair, where the published
bound is \(I+\log_2(I+2)+3\) {[}9, Theorem 4{]}, and the supremum of
\(\ell^*\) over finite pairs with \(I(X;Y)=I\) lies between
\(F_{\mathrm{bits}}(I)\) and \(F_{\mathrm{bits}}(I)+1\).

\textbf{What the theorem does not cover.} It is a worst case over pairs
with a known joint law and a given \(I\). It says nothing about a
specific channel, an unknown source, schemes without common randomness
or with a privacy constraint, or approximate and fixed-length schemes.
The code of Section 4.3 depends on the realized arrival times, unlike a
fixed code on the index such as the Zipf code, and whether it can be
implemented efficiently is not addressed.

\section{9. How this work was produced and
checked}\label{how-this-work-was-produced-and-checked}

The statement and proofs were found by AI systems (Claude Mythos 5.2,
Claude Opus and Claude Fable, Anthropic) directed by the author. These
systems also drafted the text and wrote the Lean files. The author takes
responsibility for the contents.

One statement is machine-checked: the displayed equality of Theorem 1.1
for finite alphabets, as the Lean 4 theorem
\texttt{main\_equality\_proved} (Lean 4.36.0, Mathlib v4.36.0). It
compiles with no \texttt{sorry} and depends only on Lean's three
standard axioms. The formal proofs follow the finite-alphabet arguments
of Appendices A and B, which were written from the Lean files; the
appendix text is not machine-checked.

Not machine-checked: the proofs of Sections 4 and 5 as written, the
upper bound for pairs on Polish spaces, the uniqueness of the minimizing
\(\beta\) and the formula \(F(I)=L'(\beta_0)\), the fact that the
supremum is not attained (Proposition 6.1), the properties and
expansions of \(F\) in Section 3 (other than \(F(0)=0\) and \(F\ge0\)),
the equivalence with the definition without the functional constraint
(Remarks 2.4 and 5.4), the numerical table, and every statement about
earlier work.

No human has checked the proofs or read the formal statement, so that
the formal statement says what Theorem 1.1 says rests on readings by AI
systems. Some attributions were not checked against the source
first-hand: those to {[}5{]} to {[}10{]}, {[}12{]} and {[}18{]}, and
parts of {[}1{]} to {[}3{]}. The Lean files and a check of the table of
Section 7 are at \url{https://github.com/neenvm/math} (public repository).

\section{Appendix A. A proof of the upper bound for finite alphabets
without point processes (the formalized
argument)}\label{appendix-a.-a-proof-of-the-upper-bound-for-finite-alphabets-without-point-processes-the-formalized-argument}

This appendix proves \(H^*(X\to Y)\le(I(X;Y)+L(\beta))/\beta\) for every
pair with finite alphabets and every \(\beta\in(0,1)\), hence
\(H^*(X\to Y)\le F(I(X;Y))\), without Poisson processes. It is the
argument that was formalized in Lean 4 (Section 9). The text below was
written from the Lean files and is not itself machine-checked. Remark
A.7 relates the construction to Section 4.

Throughout this appendix \(\mathcal X\) and \(\mathcal Y\) are finite
sets and \(P_{XY}\) is a probability vector on
\(\mathcal X\times\mathcal Y\) with marginals \(P_X\) and \(P_Y\); full
support is not assumed. We write \(\mathcal Y_+=\{y:P_Y(y)>0\}\) and,
for \(x\in\mathcal X\), \(\mathcal S_x=\{y:P_{XY}(x,y)>0\}\). So
\(\mathcal S_x\subset\mathcal Y_+\), and \(\mathcal S_x\) is empty
exactly when \(P_X(x)=0\). The mutual information is
\(I=I(X;Y)=\sum_x\sum_{y\in\mathcal S_x}P_{XY}(x,y)\ln\big(P_{XY}(x,y)/(P_X(x)P_Y(y))\big)\).

\textbf{Lemma A.1 (a race of finitely many exponential clocks).} Let
\(\mathcal S\) be a nonempty finite set, let \(W_y\),
\(y\in\mathcal S\), be independent \(\mathrm{Exp}(1)\) variables, let
\(\lambda_y>0\) and \(\lambda=\sum_{y\in\mathcal S}\lambda_y\), and let
\(N=\min_{y\in\mathcal S}W_y/\lambda_y\).

(a) \(N\sim\mathrm{Exp}(\lambda)\). Hence \(\ln N\) is integrable and
\(\mathbb E\ln N=-\gamma-\ln\lambda\).

(b) For \(y_0\in\mathcal S\) let \(A_{y_0}\) be the event that
\(W_{y_0}/\lambda_{y_0}<W_y/\lambda_y\) for every \(y\in\mathcal S\)
with \(y\ne y_0\). Then \(\Pr(A_{y_0})=\lambda_{y_0}/\lambda\).

(c) The events \(A_y\), \(y\in\mathcal S\), are pairwise disjoint and
their union has probability \(1\). On \(A_{y_0}\),
\(N=W_{y_0}/\lambda_{y_0}\).

\emph{Proof.} (a) For \(s\ge0\),
\(\Pr(N\ge s)=\prod_{y\in\mathcal S}\Pr(W_y\ge\lambda_ys)=e^{-\lambda s}\)
by independence. The rest is (F1).

(b) If \(\mathcal S=\{y_0\}\) the event is certain and
\(\lambda_{y_0}/\lambda=1\). Otherwise let
\(N'=\min_{y\in\mathcal S,\,y\ne y_0}W_y/\lambda_y\). It is a function
of the clocks other than \(W_{y_0}\), so it is independent of
\(W_{y_0}\), and by (a) it is exponential with rate
\(\lambda-\lambda_{y_0}\). Since
\(A_{y_0}=\{W_{y_0}/\lambda_{y_0}<N'\}\), Tonelli's theorem for the
joint law of \((W_{y_0},N')\) gives

\[\Pr(A_{y_0})=\int_0^\infty e^{-t}\,\Pr\big(N'>t/\lambda_{y_0}\big)\,dt=\int_0^\infty e^{-t}\,e^{-(\lambda-\lambda_{y_0})t/\lambda_{y_0}}\,dt=\frac{\lambda_{y_0}}{\lambda}.\]

(c) Two different indices cannot both be strict minimizers, so the
events are disjoint. By (b) their probabilities add up to
\(\sum_y\lambda_y/\lambda=1\). On \(A_{y_0}\) the minimum is attained at
\(y_0\). \(\square\)

\textbf{Lemma A.2 (Gibbs' inequality with a code on the output
alphabet).} Let \(p\) be a probability vector on \(\mathcal X\),
\(\varphi:\mathcal X\to\mathcal Y\) a map, and
\(c:\mathcal Y\to[0,\infty)\) a function with \(\sum_yc(y)\le1\) and
\(c(\varphi(x))>0\) whenever \(p(x)>0\). Then, for \(X\sim p\),

\[H(\varphi(X))\ \le\ \sum_{x:\,p(x)>0}p(x)\ln\frac1{c(\varphi(x))}.\]

\emph{Proof.} Let \(r\) be the law of \(\varphi(X)\). If \(r(y)>0\) then
\(y=\varphi(x)\) for some \(x\) with \(p(x)>0\), so \(c(y)>0\), and
\(\ln(c(y)/r(y))\le c(y)/r(y)-1\) gives
\(r(y)\ln(1/r(y))\le r(y)\ln(1/c(y))+c(y)-r(y)\). Summing over the \(y\)
with \(r(y)>0\),

\[H(\varphi(X))\le\sum_{y:\,r(y)>0}r(y)\ln\frac1{c(y)}+\sum_yc(y)-1\le\sum_{x:\,p(x)>0}p(x)\ln\frac1{c(\varphi(x))}.\qquad\square\]

\textbf{The representation.} Let \(W=(W_y)_{y\in\mathcal Y}\) be
independent \(\mathrm{Exp}(1)\) variables, independent of \(X\). This is
the shared randomness: one clock for each output letter. Its values are
written \(w=(w_y)\in\mathcal W=(0,\infty)^{\mathcal Y}\). Fix a letter
\(y_0\in\mathcal Y\). For \(x\in\mathcal X\) and \(w\in\mathcal W\) let
\(f(x,w)\) be the letter \(y\in\mathcal S_x\) such that

\[\frac{w_y}{P_{XY}(x,y)}<\frac{w_{y'}}{P_{XY}(x,y')}\quad\text{for every }y'\in\mathcal S_x,\ y'\ne y,\qquad(\mathrm A.1)\]

if there is one (there is at most one), and \(f(x,w)=y_0\) otherwise. In
particular \(f(x,w)=y_0\) when \(P_X(x)=0\). As in Definition 2.1,
\(\varphi_w=f(\cdot,w)\).

\textbf{Lemma A.3 (the representation).} (a) For all \(x\in\mathcal X\)
and \(y\in\mathcal Y\) the set \(\{w\in\mathcal W:f(x,w)=y\}\) is a
Borel set.

(b) Let \(P_X(x)>0\). Almost surely \(f(x,W)\) is a letter of
\(\mathcal S_x\) that satisfies (A.1), and
\(\Pr(f(x,W)=y)=P_{XY}(x,y)/P_X(x)\) for every \(y\in\mathcal Y\).

(c) \(P_X(x)\,\Pr(f(x,W)=y)=P_{XY}(x,y)\) for all \(x\) and \(y\). So
\((W,f)\) is a functional representation of \((X,Y)\).

\emph{Proof.} (a) For \(y\in\mathcal S_x\) let \(A_{x,y}\) be the set of
\(w\) for which \(y\) satisfies (A.1). It is a finite intersection of
sets defined by a strict inequality between two continuous functions,
hence Borel. The set \(\{w:f(x,w)=y\}\) is \(A_{x,y}\) if
\(y\in\mathcal S_x\) and empty otherwise, united, when \(y=y_0\), with
the complement of \(\bigcup_{y'\in\mathcal S_x}A_{x,y'}\).

(b) Apply Lemma A.1 with \(\mathcal S=\mathcal S_x\) and
\(\lambda_y=P_{XY}(x,y)\), so that \(\lambda=P_X(x)\). By Lemma A.1(c),
almost surely some \(y\in\mathcal S_x\) satisfies (A.1), and then
\(f(x,W)\) is that letter. By Lemma A.1(b),
\(\Pr(A_{x,y})=P_{XY}(x,y)/P_X(x)\) for \(y\in\mathcal S_x\). For
\(y\notin\mathcal S_x\) the event \(\{f(x,W)=y\}\) is contained in the
null event that no letter satisfies (A.1), and \(P_{XY}(x,y)=0\).

(c) For \(P_X(x)>0\) this is (b). If \(P_X(x)=0\) then \(P_{XY}(x,y)=0\)
for every \(y\), and both sides are \(0\): nothing is required of
\(f(x,\cdot)\) at an input of probability \(0\). Since \(X\) is
independent of \(W\), the left side is \(\Pr(X=x,\ f(X,W)=y)\).
\(\square\)

\textbf{The code.} Fix \(\beta\in(0,1)\). For \(w\in\mathcal W\) let

\[S'(w)=\sum_{y\in\mathcal Y_+}\Big(\frac{w_y}{P_Y(y)}\Big)^{-1/\beta},\]

and let

\[q'_w(y)=\frac1{S'(w)}\Big(\frac{w_y}{P_Y(y)}\Big)^{-1/\beta}\ \text{ for }y\in\mathcal Y_+,\qquad q'_w(y)=0\ \text{ for }y\notin\mathcal Y_+.\]

Then \(0<S'(w)<\infty\) and \(q'_w\) is a probability vector on
\(\mathcal Y\). Two scalings of the clocks are in use and must be kept
apart: the selection (A.1) divides \(w_y\) by the joint probability
\(P_{XY}(x,y)\), which depends on the input, and the code divides
\(w_y\) by \(P_Y(y)\), which does not. The sum is over \(\mathcal Y_+\)
only; a letter of probability \(0\) has no term.

\textbf{Lemma A.4 (the selected clock).} Let \(P_X(x)>0\) and
\(Y_x=f(x,W)\). Then \(\ln\big(W_{Y_x}/P_Y(Y_x)\big)\) is defined almost
surely, is integrable, and

\[\mathbb E\ln\frac{W_{Y_x}}{P_Y(Y_x)}=-\gamma-\ln P_X(x)+\sum_{y\in\mathcal S_x}\frac{P_{XY}(x,y)}{P_X(x)}\,\ln\frac{P_{XY}(x,y)}{P_Y(y)}.\]

Consequently
\(\sum_{x:\,P_X(x)>0}P_X(x)\,\mathbb E\ln\big(W_{Y_x}/P_Y(Y_x)\big)=I-\gamma\).

\emph{Proof.} Let \(N_x=\min_{y\in\mathcal S_x}W_y/P_{XY}(x,y)\). By
Lemma A.3(b) and Lemma A.1(c), almost surely \(Y_x\in\mathcal S_x\) and
\(W_{Y_x}/P_{XY}(x,Y_x)=N_x\), so almost surely

\[\ln\frac{W_{Y_x}}{P_Y(Y_x)}=\ln N_x+\ln\frac{P_{XY}(x,Y_x)}{P_Y(Y_x)}.\]

By Lemma A.1(a) the first term is integrable with mean
\(-\gamma-\ln P_X(x)\). The second term is a function of \(Y_x\), which
takes finitely many values, and its mean is the sum in the statement by
Lemma A.3(b). For the last assertion multiply by \(P_X(x)\) and sum over
\(x\): the result is
\(-\gamma+\sum_x\sum_{y\in\mathcal S_x}P_{XY}(x,y)\big[\ln(P_{XY}(x,y)/P_Y(y))-\ln P_X(x)\big]=I-\gamma\).
\(\square\)

\textbf{Lemma A.5 (the normalizer).} \(\ln S'(W)\) is integrable and

\[\mathbb E\ln S'(W)\ \le\ \frac{\ln\Gamma(1-\beta)+\gamma}{\beta}-\gamma.\]

\emph{Proof.} Let \(V=(V_y)_{y\in\mathcal Y_+}\) be independent
\(\mathrm{Exp}(1)\) variables, independent of \(W\). As in Lemma 4.8
they are an auxiliary device. For \(w\in\mathcal W\) and
\(v\in(0,\infty)^{\mathcal Y_+}\) put

\[M_1(w,v)=\min_{y\in\mathcal Y_+}\frac{w_y}{P_Y(y)}\,v_y^{\beta}.\]

The minimum is one of its terms, so
\(|\ln M_1(w,v)|\le\sum_{y\in\mathcal Y_+}\big(|\ln w_y|+|\ln P_Y(y)|+\beta|\ln v_y|\big)\),
and by (F1) \(\ln M_1(W,V)\) is integrable. Fubini's theorem therefore
applies: the two iterated integrals of \(\ln M_1\) are equal, and each
inner integral is an integrable function of the outer variable.

Fix \(w\). Then
\(M_1(w,V)^{1/\beta}=\min_{y\in\mathcal Y_+}V_y/\lambda_y\) with
\(\lambda_y=(w_y/P_Y(y))^{-1/\beta}\), and these rates add up to
\(S'(w)\). By Lemma A.1(a) applied to the clocks \(V_y\),

\[\mathbb E\ln M_1(w,V)=\beta\big(-\gamma-\ln S'(w)\big).\]

Fix \(v\). Then \(M_1(W,v)=\min_{y\in\mathcal Y_+}W_y/\lambda_y\) with
\(\lambda_y=P_Y(y)v_y^{-\beta}\), and these rates add up to
\(\lambda(v):=\sum_{y\in\mathcal Y_+}P_Y(y)\,v_y^{-\beta}\). By Lemma
A.1(a) applied to the clocks \(W_y\),

\[\mathbb E\ln M_1(W,v)=-\gamma-\ln\lambda(v).\]

By Fubini's theorem \(\ln S'(W)\) and \(\ln\lambda(V)\) are integrable
and
\(\beta\big(-\gamma-\mathbb E\ln S'(W)\big)=-\gamma-\mathbb E\ln\lambda(V)\),
that is

\[\mathbb E\ln S'(W)=-\gamma+\frac{\gamma+\mathbb E\ln\lambda(V)}{\beta}.\qquad(\mathrm A.2)\]

Finally \(\mathbb EV_y^{-\beta}=\Gamma(1-\beta)\) by (F2), so
\(\mathbb E\lambda(V)=\Gamma(1-\beta)\sum_{y\in\mathcal Y_+}P_Y(y)=\Gamma(1-\beta)\).
The inequality \(\ln z\le\ln c+z/c-1\) for \(z,c>0\), with
\(c=\Gamma(1-\beta)\) and \(z=\lambda(V)\), gives
\(\mathbb E\ln\lambda(V)\le\ln\Gamma(1-\beta)\), which is Jensen's
inequality for the logarithm. Insert this in (A.2). \(\square\)

This lemma is where the formalized argument has an inequality in the
place of an identity of Section 4. In Lemma 4.8 the minimum
\(M=\inf_kT_kV_k^\beta\) runs over all points of the process and is
exactly exponential with the constant rate \(\Gamma(1-\beta)\), which
gives the identity
\(\mathbb E\ln S=(\ln\Gamma(1-\beta)+\gamma)/\beta-\gamma\). Here the
minimum runs over one clock for each letter; given \(V\) it is
exponential with the random rate \(\lambda(V)\), whose mean is
\(\Gamma(1-\beta)\), and Jensen's inequality replaces the identity. The
right side of Lemma A.5 is the value of \(\mathbb E\ln S\) in Lemma 4.8,
so the resulting bound is the same \((I+L(\beta))/\beta\).

\textbf{Proposition A.6 (upper bound for finite alphabets).} For the
representation \((W,f)\) defined above, which does not depend on
\(\beta\), and for every \(\beta\in(0,1)\),

\[H(Y\mid W)\ \le\ \frac{I+L(\beta)}{\beta}.\]

Consequently \(H^*(X\to Y)\le F(I(X;Y))\) for every pair with finite
alphabets.

\emph{Proof.} Let \(\mathcal W_0\) be the set of \(w\) such that for
every \(x\) with \(P_X(x)>0\) some letter satisfies (A.1). By Lemma A.3
it is a Borel set, and \(\Pr(W\in\mathcal W_0)=1\) because there are
finitely many inputs. Let \(w\in\mathcal W_0\). For every \(x\) with
\(P_X(x)>0\) we have \(\varphi_w(x)\in\mathcal S_x\subset\mathcal Y_+\),
so \(q'_w(\varphi_w(x))>0\), and Lemma A.2 with \(p=P_X\),
\(\varphi=\varphi_w\) and \(c=q'_w\) gives

\[H\big(\varphi_w(X)\big)\ \le\ \sum_{x:\,P_X(x)>0}P_X(x)\Big[\frac1\beta\ln\frac{w_{\varphi_w(x)}}{P_Y(\varphi_w(x))}+\ln S'(w)\Big].\]

Inputs of probability \(0\) enter neither side. The left side is a
function of \(w\) that is constant on each of the finitely many Borel
sets \(\{w:\varphi_w=\varphi\}\) (Lemma A.3(a)) and is at most
\(\ln|\mathcal Y|\). The right side is integrable by Lemmas A.4 and A.5.
Integrating against the law of \(W\) and using (2.1), then Lemmas A.4
and A.5,

\[H(Y\mid W)\ \le\ \frac{I-\gamma}{\beta}+\mathbb E\ln S'(W)\ \le\ \frac{I-\gamma}{\beta}+\frac{\ln\Gamma(1-\beta)+\gamma}{\beta}-\gamma=\frac{I+L(\beta)}{\beta}.\]

Finally \(H^*(X\to Y)\le H(Y\mid W)\) by the definition of \(H^*\), and
the infimum over \(\beta\) gives the second statement. \(\square\)

\textbf{Remark A.7 (relation to Section 4; not formalized).} Let
\(\mathcal Y\) be finite and consider the construction of Section 4.2.
For \(y\in\mathcal Y_+\) let \(k(y)\) be the first index \(k\) with
\(Y_k=y\); almost surely it exists. For numbers \(s_y\ge0\) the events
\(\{T_{k(y)}>s_y\}=\{\Pi((0,s_y]\times\{y\})=0\}\),
\(y\in\mathcal Y_+\), concern the counts of pairwise disjoint sets, so
\(\Pr(T_{k(y)}>s_y\text{ for all }y\in\mathcal Y_+)=\prod_ye^{-s_yP_Y(y)}\).
Hence the variables \(W_y=P_Y(y)\,T_{k(y)}\) are independent
\(\mathrm{Exp}(1)\) variables. If \(P_X(x)>0\) and \(y\in\mathcal S_x\),
then \(r_x(y)=P_{XY}(x,y)/(P_X(x)P_Y(y))\) and

\[a_{k(y)}(x,R)=\frac{T_{k(y)}}{r_x(y)}=P_X(x)\,\frac{W_y}{P_{XY}(x,y)}.\]

So the quantity compared in (A.1) is the arrival time \(a_k\) of Section
4.2 at the first arrival with mark \(y\), divided by \(P_X(x)\). By the
first step of the proof of Proposition 6.1 the selected index \(K(x,R)\)
is always the first arrival of its mark. Therefore, for every \(x\) with
\(P_X(x)>0\), almost surely the output (4.2) is the letter selected by
(A.1), \(T_K=W_Y/P_Y(Y)\), and the normalizer \(S'\) of Proposition 6.1
equals \(S'(W)\). In this sense the present appendix is the argument of
Section 4 restricted to the first arrival of each mark: Lemmas A.3 and
A.4 are Lemmas 4.3 and 4.4 for these points, the code \(q'_w\) is the
code \(q'_w\) of Proposition 6.1, and Lemma A.5 bounds
\(\mathbb E\ln S'\) directly, where Section 6 compares \(S'\) with the
full sum \(S\) of Lemma 4.8. As written, the argument is valid only for
a finite output alphabet: it needs a first arrival for each output
letter, and it uses finite minima and finite sums. It gives nothing for
a law \(P_Y\) without atoms, so it does not replace Section 4 for pairs
on Polish spaces. As written it uses Jensen's inequality in its
non-strict form. Since \(\lambda(V)\) is not almost surely constant, the
inequality of Lemma A.5 is in fact strict for every \(\beta\in(0,1)\).
Taking \(\beta=\beta_0\), at which the infimum defining \(F(I)\) is
attained when \(I>0\) (Proposition 3.2(a), not formalized), the argument
then also gives \(H^*<F(I)\) when both alphabets are finite and \(I>0\),
but nothing for an input alphabet that is not finite.

\section{Appendix B. The lower bound without the strong law, Fatou's
lemma or convergence of derivatives (the formalized
argument)}\label{appendix-b.-the-lower-bound-without-the-strong-law-fatous-lemma-or-convergence-of-derivatives-the-formalized-argument}

This appendix proves that for every \(I_0>0\) and every
\(\varepsilon>0\) there is a finite-valued pair with \(I(X;Y)=I_0\)
exactly and \(H^*(X\to Y)\ge F(I_0)-\varepsilon\), which is equivalent
to the statement of Proposition 5.9 (with \(\varepsilon\) in place of
\(2\varepsilon\) and \(\ge\) in place of \(>\)). It uses no strong law,
no convergence of derivatives and no Fatou's lemma, and neither
\(\beta_0\) nor \(L'\) away from \(0\). It is the argument that was
formalized in Lean 4 (Section 9). The text below was written from the
Lean files and is not itself machine-checked. Its last paragraph says
which parts of Section 5 it replaces.

\subsection{B.1 The source and the dual
inequality}\label{b.1-the-source-and-the-dual-inequality}

Let \(G_1,\dots,G_n\) be independent standard Gumbel variables and let
\(\mathcal Q\) be a finite partition of \(\mathbb R\) into Borel sets,
with set of cells \(\mathcal C\). In contrast with Section 5.1, the
cells need not be intervals and may have probability \(0\). For
\(c\in\mathcal C\) let

\[q(c)=\Pr(G_1\in c),\qquad a(c)=\mathbb E[G_1\mid G_1\in c]-\gamma\ \text{ if }q(c)>0,\qquad a(c)=0\ \text{ if }q(c)=0,\]

so that \(q(c)\,a(c)=\mathbb E[(G_1-\gamma)\mathbf 1\{G_1\in c\}]\) in
both cases. The source is \(X=(X_1,\dots,X_n)\), where \(X_i\) is the
cell that contains \(G_i\); its law on \(\mathcal C^n\) is the product
law \(q^{\otimes n}\). (In the Lean files \(G_i=-\ln T_i\) with
\(T_i\sim\mathrm{Exp}(1)\), and the partition is a partition of the
values of \(T_i\).)

\textbf{Lemma B.1 (dual inequality for an arbitrary finite partition).}
For every \(n\ge1\) and every map
\(\varphi:\mathcal C^n\to\{1,\dots,n\}\),
\(\mathbb E\,a(X_{\varphi(X)})\le H(\varphi(X))\).

\emph{Proof.} The proof of Lemma 5.2 applies word for word. It uses of
the partition only that its cells are measurable and that
\(\mathbb E[G_j\mid X_j]=a(X_j)+\gamma\) almost surely, and the latter
holds because \(X_j\) lies in a cell of probability \(0\) with
probability \(0\). \(\square\)

\textbf{Lemma B.2 (converse).} Let \(X\) have the law \(q^{\otimes n}\)
on \(\mathcal C^n\) and let \(Y\) take values in \(\{1,\dots,n\}\),
jointly distributed with \(X\). Then
\(H^*(X\to Y)\ge\rho:=\mathbb E\,a(X_Y)\).

\emph{Proof.} Let \((R,f)\) be a functional representation of \((X,Y)\)
and, for each of the finitely many maps
\(\varphi:\mathcal C^n\to\{1,\dots,n\}\), let
\(\alpha(\varphi)=\Pr(\varphi_R=\varphi)\). By the first part of the
proof of Lemma 2.3 (up to the words ``by independence''), which does not
use the hypothesis \(P_X(x)>0\), these events are measurable,
\(H(Y\mid R)=\sum_\varphi\alpha(\varphi)H(\varphi(X))\), and
\(\Pr(X=x,Y=i)=\Pr(X=x)\sum_\varphi\alpha(\varphi)\mathbf 1\{\varphi(x)=i\}\).
By Lemma B.1,

\[H(Y\mid R)\ \ge\ \sum_\varphi\alpha(\varphi)\sum_x\Pr(X=x)\,a\big(x_{\varphi(x)}\big)=\sum_{x,i}\Pr(X=x,Y=i)\,a(x_i)=\rho.\qquad\square\]

\subsection{B.2 The tilted channel: exact identities and two
inequalities}\label{b.2-the-tilted-channel-exact-identities-and-two-inequalities}

In this subsection \(q\) is any probability vector on a finite set
\(\mathcal C\), \(a:\mathcal C\to\mathbb R\) is any function, \(n\ge1\),
and \(X\sim q^{\otimes n}\). For every real \(\beta\) let
\(Z_\beta(x)\), \(\tau_\beta(i\mid x)\), the pair \((X,Y)\),
\(\rho_n(\beta)\) and \(I_n(\beta)\) be defined by the formulas of
Section 5.2 (which are written there for \(\beta\ge0\)), and put

\[\tilde\Lambda_n(\beta)=\mathbb E\ln\frac{Z_\beta(X)}n=\Lambda_n(\beta)-\ln n,\qquad m_\beta=\sum_{c\in\mathcal C}q(c)e^{\beta a(c)},\qquad L_{\mathcal Q}(\beta)=\ln m_\beta.\]

\textbf{Lemma B.3 (the tilted channel).} (a) \(Y\) is uniform on
\(\{1,\dots,n\}\), and for every real \(\beta\)

\[I_n(\beta)=\beta\,\rho_n(\beta)-\tilde\Lambda_n(\beta).\qquad(\mathrm B.1)\]

(b) \(\tilde\Lambda_n(0)=0\) and \(I_n(0)=0\), and
\(\beta\mapsto I_n(\beta)\) is continuous on \(\mathbb R\).

(c) Tangent inequality: for all real \(\beta\) and \(b\),
\(\tilde\Lambda_n(\beta)+(b-\beta)\,\rho_n(\beta)\le\tilde\Lambda_n(b)\).

\emph{Proof.} (a) That \(Y\) is uniform is Lemma 5.5(a). For every \(x\)
with \(\Pr(X=x)>0\) and every \(i\),

\[\frac{\Pr(X=x,Y=i)}{\Pr(X=x)\,\Pr(Y=i)}=\frac{\tau_\beta(i\mid x)}{1/n}=\frac{e^{\beta a(x_i)}}{Z_\beta(x)/n}.\]

Taking logarithms and averaging over \((X,Y)\) gives (B.1); no
derivative is involved.

(b) \(Z_0(x)=n\), so \(\tilde\Lambda_n(0)=0\) and, by (B.1),
\(I_n(0)=0\). Both \(\rho_n\) and \(\tilde\Lambda_n\) are finite sums of
continuous functions of \(\beta\), so \(I_n\) is continuous by (B.1).

(c) Fix \(x\) and let \(\bar a=\sum_i\tau_\beta(i\mid x)\,a(x_i)\).
Since \(e^t\ge1+t\), for every \(i\)

\[e^{ba(x_i)}=e^{(b-\beta)\bar a}\,e^{\beta a(x_i)}\,e^{(b-\beta)(a(x_i)-\bar a)}\ \ge\ e^{(b-\beta)\bar a}\,e^{\beta a(x_i)}\big(1+(b-\beta)(a(x_i)-\bar a)\big).\]

Summing over \(i\), the term with the factor \((b-\beta)\) vanishes,
because \(\sum_ie^{\beta a(x_i)}(a(x_i)-\bar a)=0\) by the definition of
\(\bar a\). So \(Z_b(x)\ge e^{(b-\beta)\bar a}Z_\beta(x)\), that is
\(\ln(Z_b(x)/n)\ge\ln(Z_\beta(x)/n)+(b-\beta)\bar a\). Averaging over
\(X\) gives the claim, since the mean of \(\bar a\) is
\(\rho_n(\beta)\). \(\square\)

\textbf{Lemma B.4 (comparison with \(L_{\mathcal Q}\), for every
\(n\)).} (a) \(\tilde\Lambda_n(\beta)\le L_{\mathcal Q}(\beta)\) for
every real \(\beta\).

(b) If \(|a(c)|\le B\) for all \(c\in\mathcal C\) and \(0\le\beta\le1\),
then \(\tilde\Lambda_n(\beta)\ge L_{\mathcal Q}(\beta)-e^{4B}/n\).

\emph{Proof.} Let
\(\bar Z=Z_\beta(X)/n=n^{-1}\sum_{j\le n}e^{\beta a(X_j)}\). It is the
mean of \(n\) independent, identically distributed variables with
expectation \(m_\beta\), so \(\mathbb E\bar Z=m_\beta\).

(a) \(\ln\bar Z\le\ln m_\beta+\bar Z/m_\beta-1\); take expectations.
This is Jensen's inequality.

(b) Each \(e^{\beta a(X_j)}\) lies in \([e^{-B},e^{B}]\), hence so do
\(\bar Z\) and \(m_\beta\). From \(\ln u\ge1-1/u\) with
\(u=\bar Z/m_\beta\),

\[\ln\bar Z-\ln m_\beta\ \ge\ 1-\frac{m_\beta}{\bar Z}=\frac{\bar Z-m_\beta}{m_\beta}-\frac{(\bar Z-m_\beta)^2}{m_\beta\bar Z}\ \ge\ \frac{\bar Z-m_\beta}{m_\beta}-e^{2B}(\bar Z-m_\beta)^2,\]

because \(m_\beta\bar Z\ge e^{-2B}\). Take expectations. The first term
has mean \(0\). By independence \(\mathbb E(\bar Z-m_\beta)^2\) is
\(1/n\) times the variance of \(e^{\beta a(X_1)}\), which is at most
\(e^{2B}\) because \(|e^{\beta a(X_1)}-m_\beta|\le e^{B}\). Hence
\(\tilde\Lambda_n(\beta)-L_{\mathcal Q}(\beta)\ge-e^{2B}\cdot e^{2B}/n\).
\(\square\)

\subsection{\texorpdfstring{B.3 Two facts about \(L\), and the
partition}{B.3 Two facts about L, and the partition}}\label{b.3-two-facts-about-l-and-the-partition}

\textbf{Lemma B.5.} \(L(\beta)\ge0\) and
\(L(\beta)\ge-\gamma-\ln(1-\beta)\) for \(0\le\beta<1\). Hence \(L\) is
unbounded on \((1/2,1)\), and \(F(I)\ge0\) for every \(I\ge0\).

\emph{Proof.} The function \(\ln\Gamma\) is convex on \((0,\infty)\) (a
standard fact; the formal proof takes it from Mathlib), and its
derivative at \(1\) is \(\Gamma'(1)=-\gamma\) by (F1). So it lies above
its tangent at \(1\): \(\ln\Gamma(1+s)\ge-\gamma s\) for \(s>-1\). With
\(s=-\beta\) this is \(\ln\Gamma(1-\beta)\ge\gamma\beta\), that is
\(L(\beta)\ge0\). With \(s=1-\beta\) and
\(\Gamma(2-\beta)=(1-\beta)\Gamma(1-\beta)\) it is
\(\ln\Gamma(1-\beta)\ge-\gamma(1-\beta)-\ln(1-\beta)\), that is
\(L(\beta)\ge-\gamma-\ln(1-\beta)\). Finally \(F(I)\) is an infimum of
numbers \((I+L(\beta))/\beta\ge0\). \(\square\)

\textbf{Lemma B.6 (the partition).} (a) For every finite partition of
\(\mathbb R\) into Borel sets and every \(\beta\in[0,1)\),
\(L_{\mathcal Q}(\beta)\le L(\beta)\).

(b) For every \(\beta_+\in(0,1)\) and every \(\delta>0\) there is a
partition \(\mathcal Q\) of \(\mathbb R\) into finitely many intervals
such that \(L(\beta)-\delta\le L_{\mathcal Q}(\beta)\) for all
\(\beta\in[0,\beta_+]\).

\emph{Proof.} Write \(G'=G_1-\gamma\). (a) For every cell \(c\) and
every real \(g\),
\(e^{\beta g}\ge e^{\beta a(c)}\big(1+\beta(g-a(c))\big)\). Put \(g=G'\)
and integrate over the event \(\{G_1\in c\}\): since
\(\mathbb E[G'\mathbf 1\{G_1\in c\}]=q(c)a(c)\), the result is
\(\mathbb E[e^{\beta G'}\mathbf 1\{G_1\in c\}]\ge q(c)e^{\beta a(c)}\).
Summing over the cells, \(m_\beta\le\mathbb Ee^{\beta G'}=e^{L(\beta)}\)
by (F2); the right side is finite because \(\beta<1\).

(b) Let \(\eta=\delta/2\) and \(\theta=\min(1/2,\delta/4)\). For an
integer \(k\ge1\) let \(\mathcal Q_{\eta,k}\) be the partition of the
line of values of \(G_1\) according to the value of \(G'=G_1-\gamma\):
its \(2k-1\) \emph{interior} cells are the sets
\(\{j\eta\le G'<(j+1)\eta\}\), \(j=1-k,\dots,k-1\), and its two tail
cells are \(\{G'<(1-k)\eta\}\) and \(\{G'\ge k\eta\}\); each is an
interval of values of \(G_1\). Let \(D_k\) be the event that \(G_1\)
lies in an interior cell, that is \((1-k)\eta\le G'<k\eta\). The
variable \(1+e^{\beta_+G'}\) is integrable, because \(\beta_+<1\), and
the events \(D_k\) increase to the whole space. By monotone convergence
there is \(k\) with

\[\mathbb E\big[(1+e^{\beta_+G'})\mathbf 1_{D_k^{\,c}}\big]<\theta.\]

Fix this \(k\), let \(\mathcal Q=\mathcal Q_{\eta,k}\) and let
\(0\le\beta\le\beta_+\). For every real \(g\) we have
\(e^{\beta g}\le1+e^{\beta_+g}\) (the left side is at most \(1\) if
\(g\le0\) and at most \(e^{\beta_+g}\) if \(g>0\)). So
\(\mathbb E[e^{\beta G'}\mathbf 1_{D_k^{\,c}}]<\theta\), and therefore
\(\mathbb E[e^{\beta G'}\mathbf 1_{D_k}]>e^{L(\beta)}-\theta\). On the
interior cell \(c=\{j\eta\le G'<(j+1)\eta\}\) we have
\(e^{\beta G'}\le e^{\beta(j\eta+\eta)}\), and \(a(c)\ge j\eta\) if
\(q(c)>0\), so

\[\mathbb E\big[e^{\beta G'}\mathbf 1\{G_1\in c\}\big]\le q(c)\,e^{\beta j\eta}e^{\beta\eta}\le e^{\beta\eta}\,q(c)\,e^{\beta a(c)},\]

and this holds trivially if \(q(c)=0\). Summing over the interior cells,

\[m_\beta\ \ge\ e^{-\beta\eta}\big(e^{L(\beta)}-\theta\big)\ \ge\ e^{-\eta}\,e^{L(\beta)}(1-\theta)\ \ge\ e^{L(\beta)-\eta-2\theta}.\]

The second inequality uses \(e^{L(\beta)}\ge1\) (Lemma B.5) and
\(\beta\le1\), and the third uses \(1-\theta\ge e^{-2\theta}\) for
\(0\le\theta\le1/2\). Since \(\eta+2\theta\le\delta\), this is
\(L_{\mathcal Q}(\beta)\ge L(\beta)-\delta\). \(\square\)

\subsection{B.4 The conclusion}\label{b.4-the-conclusion}

\textbf{Proposition B.7 (lower bound).} For every \(I_0>0\) and every
\(\varepsilon>0\) there is a finite-valued pair \((X,Y)\) with
\(I(X;Y)=I_0\) and \(H^*(X\to Y)\ge F(I_0)-\varepsilon\).

\emph{Proof.} The constants are chosen in the following order.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \(\beta_-=\min\big(1/2,\ I_0/(2(F(I_0)+1))\big)\), which is positive
  because \(F(I_0)\ge0\) (Lemma B.5), and
  \(\delta=\min(\varepsilon\beta_-,\ I_0/2,\ 1)\).
\item
  \(\beta_+\in(1/2,1)\) with \(L(\beta_+)>I_0+2L(1/2)+1\) (Lemma B.5).
\item
  A partition \(\mathcal Q\) as in Lemma B.6(b) for \(\beta_+\) and
  \(\delta/2\), with its \(q\) and \(a\); a number \(B\) with
  \(|a(c)|\le B\) for all cells; and an integer \(n>2e^{4B}/\delta\).
\end{enumerate}

By Lemma B.4 and Lemma B.6, for this \(\mathcal Q\) and \(n\),

\[\tilde\Lambda_n(\beta)\ \ge\ L(\beta)-\delta\quad\text{for }0\le\beta\le\beta_+,\qquad\tilde\Lambda_n(1/2)\ \le\ L(1/2).\qquad(\mathrm B.2)\]

\emph{The value at \(\beta_+\).} The tangent inequality of Lemma B.3(c)
at \(\beta_+\) toward \(b=1/2\) reads
\((\beta_+-1/2)\,\rho_n(\beta_+)\ge\tilde\Lambda_n(\beta_+)-\tilde\Lambda_n(1/2)\).
With (B.1) and (B.2),

\[\Big(\beta_+-\frac12\Big)I_n(\beta_+)\ \ge\ \frac12\tilde\Lambda_n(\beta_+)-\beta_+\tilde\Lambda_n(1/2)\ \ge\ \frac12\big(L(\beta_+)-\delta\big)-L(1/2)\ >\ \frac{I_0}2\ >\ \Big(\beta_+-\frac12\Big)I_0.\]

Here \(\beta_+\tilde\Lambda_n(1/2)\le\beta_+L(1/2)\le L(1/2)\) because
\(0<\beta_+<1\) and \(L(1/2)\ge0\); the third inequality is the choice
of \(\beta_+\) together with \(\delta\le1\); the last holds because
\(\beta_+<1\). Hence \(I_n(\beta_+)>I_0\). This is the only use of the
tangent inequality, and the only use of the upper bound in (B.2).

\emph{The root.} By Lemma B.3(b), \(I_n\) is continuous on
\([0,\beta_+]\) with \(I_n(0)=0<I_0<I_n(\beta_+)\). By the intermediate
value theorem there is \(\beta'\in(0,\beta_+)\) with
\(I_n(\beta')=I_0\). Let \((X,Y)\) be the source of Section B.1 and the
tilted channel with this \(\mathcal Q\), \(n\) and \(\beta'\). It is
finite-valued and \(I(X;Y)=I_0\). By (B.1) and (B.2),

\[\beta'\rho_n(\beta')=I_0+\tilde\Lambda_n(\beta')\ \ge\ I_0+L(\beta')-\delta.\]

If \(\beta'\ge\beta_-\): by the definition of \(F\) as an infimum,
\(F(I_0)\le(I_0+L(\beta'))/\beta'\), so
\(\rho_n(\beta')\ge F(I_0)-\delta/\beta'\ge F(I_0)-\varepsilon\beta_-/\beta'\ge F(I_0)-\varepsilon\).

If \(\beta'<\beta_-\): since \(L(\beta')\ge0\) and \(\delta\le I_0/2\),
we get \(\beta'\rho_n(\beta')\ge I_0/2\), so
\(\rho_n(\beta')\ge I_0/(2\beta')>I_0/(2\beta_-)\ge F(I_0)+1\).

In both cases \(\rho_n(\beta')\ge F(I_0)-\varepsilon\), and
\(H^*(X\to Y)\ge\rho_n(\beta')\) by Lemma B.2 with the dual inequality
of Lemma B.1. \(\square\)

\textbf{Remark B.8 (the case \(I=0\) and the assembly).} \(F(0)=0\): by
Lemma B.5, \(0\le F(0)\le L(\beta)/\beta\) for every \(\beta\in(0,1)\),
and \(L(\beta)/\beta\to0\) as \(\beta\to0\) because \(L(0)=0\) and the
derivative of \(L\) at \(0\) is \(-\Gamma'(1)-\gamma=0\). For \(I=0\)
the set of values of \(H^*\) over finite-valued pairs with \(I(X;Y)=0\)
is nonempty (a pair of constants), its elements are nonnegative, and
they are at most \(F(0)=0\) by Proposition A.6; so its supremum is
\(0=F(0)\). For \(I>0\), Proposition A.6 shows that \(F(I)\) is an upper
bound of the corresponding set and Proposition B.7, for every
\(\varepsilon>0\), that it is the least one. This is the content of
\texttt{F\_zero} and \texttt{zero\_proved} (\texttt{Zero.lean}) and of
\texttt{main\_equality\_proved} (\texttt{Final.lean}). The statement
\texttt{zero\_proved} also says that a product law has \(H^*=0\); the
equality does not need it.

\textbf{What this replaces in Section 5.} The argument keeps Lemma 5.1
in its case \(c_i=\ln p_i\) with \(\sum_ip_i=1\), as an inequality,
Lemma 5.2, Proposition 5.3 in the form of Lemma B.2, Lemma 5.5(a), Lemma
5.5(c) in the form (B.1) with \(\rho_n\) in place of \(\Lambda_n'\), the
Jensen half of Lemma 5.8, and the continuity of \(I_n\) and \(I_n(0)=0\)
from Lemma 5.5(d). It neither uses nor formalizes Lemma 5.5(b), the
monotonicity in Lemma 5.5(d), Lemmas 5.6 and 5.7, the Fatou half of
Lemma 5.8 with its partitions \(\mathcal Q_m\), and in Proposition 5.9
the number \(\beta_0\), the points \(\beta_\pm\) chosen through \(L'\)
and \(F(I_0)=L'(\beta_0)\). Remark 5.4 is not formalized.

\section{References}\label{references}

{[}1{]} C. T. Li, ``Discrete Layered Entropy, Conditional Compression
and a Tighter Strong Functional Representation Lemma,''
arXiv:2501.13736, version 4, 27 July 2026 (version 1: 23 January 2025).

{[}2{]} C. T. Li, ``The Optimal Constant for One-Shot Channel Simulation
and Strong Functional Representation Lemma,'' arXiv:2611.13397, version
1, 10 November 2026.

{[}3{]} C. T. Li and A. El Gamal, ``Strong Functional Representation
Lemma and Applications to Coding Theorems,'' IEEE Transactions on
Information Theory, vol.~64, no. 11, pp.~6967-6978, 2018.
arXiv:1701.02827.

{[}4{]} G. Flamich, S. Hill, F. Alajaji and T. Linder, ``Functional
Information, Optimal Channel Simulation and Lossy Source Coding,''
arXiv:2611.20279, version 2, 28 November 2026.

{[}5{]} S. Hill, F. Alajaji, T. Linder and G. Flamich, ``Rejection
Sampling is Optimal for Relative Entropy Coding,'' arXiv:2604.23076,
version 3, 24 July 2026.

{[}6{]} Y. Liu, W.-N. Chen, A. Özgür and C. T. Li, ``Universal Exact
Compression of Differentially Private Mechanisms,'' arXiv:2405.20782,
version 2, 10 November 2024. Also in Advances in Neural Information
Processing Systems 37, 2024.

{[}7{]} T. Hazan, F. Orabona, A. D. Sarwate, S. Maji and T. Jaakkola,
``High Dimensional Inference with Random Maximum A-Posteriori
Perturbations,'' arXiv:1602.03571, version 3, 30 May 2017. Journal
version: IEEE Transactions on Information Theory, vol.~65, no. 10,
pp.~6539-6560, 2019. Theorem and corollary numbers are cited from the
arXiv version.

{[}8{]} S. E. Coban, Y. Y. Shkel and E. Telatar, ``Structure and
Complexity of Perfect Functional Representations,'' arXiv:2611.25094,
version 1, 18 November 2026.

{[}9{]} C. T. Li, ``Channel Simulation: Theory and Applications to Lossy
Compression and Differential Privacy,'' Foundations and Trends in
Communications and Information Theory, vol.~21, no. 6, pp.~847-1106,
2024. doi:\url{10.1561/0100000141}.

{[}10{]} J. F. C. Kingman, Poisson Processes. Oxford University Press,
Oxford, 1992. doi:\url{10.1093/oso/9780198536932.001.0001}.

{[}11{]} G. Last and M. Penrose, Lectures on the Poisson Process.
Cambridge University Press, Cambridge, 2017. doi:\url{10.1017/9781316104477}.
Theorem numbers are cited from the version of 21 August 2017 that the
authors host online.

{[}12{]} R. T. Rockafellar, Convex Analysis. Princeton University Press,
Princeton, 1970.

{[}13{]} D. Davis, P. Ivanisvili, T. Tao and contributors, Optimization
Constants in Mathematics, web repository, constant 32, ``Constant term
of one-shot channel simulation,''
\url{https://teorth.github.io/optimizationproblems/constants/32a.html}, read
12 December 2026.

{[}14{]} NIST Digital Library of Mathematical Functions,
\url{https://dlmf.nist.gov/}, Section 5.7, read 12 December 2026.

{[}15{]} A. Yehudayoff, ``A note on shifting distributions via Poisson
races,'' arXiv:2608.26996, version 1, 27 August 2026.

{[}16{]} A. Galichon and B. Salanié, ``Cupid's Invisible Hand: Social
Surplus and Identification in Matching Models,'' The Review of Economic
Studies, vol.~89, no. 5, pp.~2600-2629, 2022.
doi:\url{10.1093/restud/rdab090}. arXiv:2106.02371, version 2, 29 January
2023; section and theorem numbers are cited from the arXiv version.

{[}17{]} Z. He, ``An effective exact value for the layered-entropy
simulation constant,'' Zenodo, version 1.0, 10 December 2026.
doi:\url{10.5281/zenodo.25038512}.

{[}18{]} M. D. Donsker and S. R. S. Varadhan, ``Asymptotic evaluation of
certain Markov process expectations for large time. IV,'' Communications
on Pure and Applied Mathematics, vol.~36, no. 2, pp.~183-212, 1983.
doi:\url{10.1002/cpa.3160360204}. Cited as the source that {[}19, Theorem
4.6{]} names; the paper itself was not read.

{[}19{]} Y. Polyanskiy and Y. Wu, Information Theory: From Coding to
Learning. Cambridge University Press, Cambridge.
doi:\url{10.1017/9781108966351} (date of issue in the Crossref record: 31
December 2024). The theorem number is cited from the prepublication
version of 16 August 2024 that the authors host online.

{[}20{]} A. Galichon and B. Salanié, ``Cupid's Invisible Hand: Social
Surplus and Identification in Matching Models,'' working paper, version
dated 17 September 2012. HAL: hal-01053710, version 1 (deposited 1
August 2014). An earlier version of {[}16{]}; cited for the date of
Proposition 2.

{[}21{]} K. X. Chiong, A. Galichon and M. Shum, ``Duality in dynamic
discrete-choice models,'' Quantitative Economics, vol.~7, no. 1,
pp.~83-115, 2016. doi:\url{10.3982/QE436}.

{[}22{]} V. J. Hotz and R. A. Miller, ``Conditional Choice Probabilities
and the Estimation of Dynamic Models,'' The Review of Economic Studies,
vol.~60, no. 3, pp.~497-529, 1993. doi:\url{10.2307/2298122}.